\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d54d06dd76a3cfe120b093b4aa66eda28fff52b0c7d17de81ef9a86fdf999723}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\nset}[1]{[#1]}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}[1]{\mathrm M_{#1}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\rd}{D}
\DeclareMathOperator{\chr}{char}
\DeclareMathOperator{\graph}{graph}
\newcommand{\rkn}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\comm}[2]{[#1,#2]}
\newcommand{\Pst}[3]{P_{#1}(#2,#3)}
\newcommand{\Pad}[3]{P^{+}_{#1}(#2,#3)}
\newcommand{\Nst}[2]{N_{#1}(#2)}
\newcommand{\gindex}[2]{[#1:#2]}
\newcommand{\Tor}[1]{T(#1)}
\newcommand{\Tfo}[1]{T'(#1)}
\newcommand{\dplus}[2]{d_{+}(#1,#2)}
\newcommand{\sdist}[2]{\Delta(#1,#2)}
\newcommand{\bx}[1]{Q_{#1}}
\newcommand{\Hank}[2]{\mathcal H_{#1}(#2)}
\newcommand{\Sh}[2]{S_{#1}(#2)}
\newcommand{\rfact}[1]{\textup{(R#1)}}

\title{Uniform rank stability and virtually abelian groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Uniform rank stability and virtually abelian groups}

\hypersetup{
  pdftitle={Uniform rank stability and virtually abelian groups},
  pdfauthor={Yifeng Li},
  pdfsubject={We characterise uniform stability in the normalised rank metric among finitely generated residually finite groups over algebraically closed fields of characteristic zero. It is equivalent to virtual abelianness and to linear repair in the same dimension with some coefficient. The positive direction follows from a same-dimensional repair theorem for finitely generated abelian groups over every algebraically closed field, including groups with torsion divisible by the characteristic, and a finite-index transfer theorem with linear dependence on the index. The negative direction combines a dimension obstruction for irreducible representations over arbitrary fields with a bound on the index of abelian normal subgroups of finite linear groups. In particular, the infinite cyclic group is neither uniformly stable nor linearly repairable over fields with irreducible polynomials of unbounded degree, such as the rationals and every finite field. We also obtain uniform bounds on differences of powers of invertible matrices from a finite triangle of rank tests, over every field. All coefficients are explicit. These results are formalised in Lean 4.},
  pdfkeywords={uniform stability, rank metric, near representations, virtually abelian groups, almost commuting matrices, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We characterise uniform stability in the normalised rank metric among finitely generated
residually finite groups over algebraically closed fields of characteristic zero. It is equivalent
to virtual abelianness and to linear repair in the same dimension with some coefficient. The
positive direction follows from a same-dimensional repair theorem for finitely generated abelian
groups over every algebraically closed field, including groups with torsion divisible by the
characteristic, and a finite-index transfer theorem with linear dependence on the index. The
negative direction combines a dimension obstruction for irreducible representations over
arbitrary fields with a bound on the index of abelian normal subgroups of finite linear groups. In particular, the infinite cyclic group is neither uniformly stable nor linearly
repairable over fields with irreducible polynomials of unbounded degree, such as the rationals and
every finite field. We also obtain uniform bounds on differences of powers of invertible matrices
from a finite triangle of rank tests, over every field. All coefficients are explicit. These results
are formalised in Lean~4.
\end{abstract}

\keywords{uniform stability, rank metric, near representations, virtually abelian groups, almost
commuting matrices, formal verification}

\section{Introduction and previous work}\label{sec:intro}


We study uniform stability with fixed target dimension, using the normalised rank distance on
general linear groups. We also study its quantitative version with a linear modulus. For matrices
$X,Y$ over a field $k$ we write $\rd(X,Y)=\rk(X-Y)$. For the normalised Hilbert--Schmidt distance
on unitary groups, Akhtiamov and Dogon prove that a finitely generated residually finite group is
uniformly stable if and only if it is virtually abelian \cite[Theorem~1.4, p.~2]{AkhtiamovDogon}.

\begin{definition}\label{def:stable}
Let $k$ be a field and $C\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For a group $G$, $\Pst kGC$ means: for all $d,r\in\N$ and every map $f\colon G\to\GL_d(k)$
with $\rd(f(xy),f(x)f(y))\le r$ for all $x,y\in G$ there is a homomorphism $\rho\colon
G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le Cr$ for every $x\in G$.
\item For an abelian group $A$, written additively, $\Pad kAC$ means: for all $d,r\in\N$ and every
map $f\colon A\to\GL_d(k)$ with $\rd(f(x+y),f(x)f(y))\le r$ for all $x,y\in A$ there is a
homomorphism $\rho\colon A\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le Cr$ for every $x\in A$.
\item For a group $G$, $\Nst kG$ means: for every real $\varepsilon>0$ there is a real $\delta>0$
such that for every $d\in\N$ with $d>0$ and every map $f\colon G\to\GL_d(k)$ with
$\rd(f(xy),f(x)f(y))\le\delta d$ for all $x,y\in G$ there is a homomorphism $\rho\colon
G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le\varepsilon d$ for every $x\in G$.
\end{enumerate}
\end{definition}

For an additively written group $A$, a homomorphism $\rho\colon A\to\GL_d(k)$ is a map with
$\rho(x+y)=\rho(x)\rho(y)$ for all $x,y\in A$, that is, a homomorphism on $A$ written
multiplicatively, and $\Pst kAC$ and $\Nst kA$ refer to $A$ written multiplicatively.
The defect of a map $f\colon G\to\GL_d(k)$ is the largest value of $\rd(f(xy),f(x)f(y))$ for
$x,y\in G$, and for an additively written group the largest value of $\rd(f(x+y),f(x)f(y))$.
For a subgroup $H$ of $G$ the index $\gindex GH\in\N$ is $0$ when the index is infinite; a subgroup
$H$ is called abelian if $xy=yx$ for all $x,y\in H$, and no normality is assumed. For an abelian
group $A$, $\Tor A\in\N$ is the number of elements of its torsion subgroup, and for a group $H$,
$\Tfo H\in\N$ is the number of its elements of finite order, both $0$ when infinite; the conditions
$\Tor A\ne0$ and $\Tfo H\ne0$ in $k$ refer to the images of these numbers in $k$. We write $\#k$ for
the cardinal of $k$; countable includes finite.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $k$ be an algebraically closed field of characteristic zero and $G$ a finitely generated
residually finite group. Then $G$ has an abelian subgroup $H$ with $\gindex GH\ne0$ if and only if
$\Nst kG$ holds, and $\Nst kG$ holds if and only if $\Pst kGC$ holds for some $C\in\N$.
\end{theorem}
\endgroup

Akhtiamov and Dogon compress an irreducible unitary representation of dimension $n$ to $n-1$
coordinates in the Hilbert--Schmidt setting \cite[Proposition~2.3, p.~4]{AkhtiamovDogon}. Bachner
proves the corresponding rank estimates for compressions \cite[Lemma~2.1, p.~7]{BachnerUniform} and
applies compression in codimension one to semisimple Lie groups and their lattices
\cite[Corollary~3.7, p.~19, and the proof of Theorem~1.1]{BachnerUniform}. Over every field,
\cref{prop:separation} combines compression with an almost invariant graph. In the rank metric over $\C$, Bachner proves that irreducible lattices in connected linear
semisimple real Lie groups defined over $\Q$ of rank at least two without compact factors are
unstable \cite[Theorem~1.1, p.~2]{BachnerUniform}, and that groups surjecting onto the free group of
rank two are not even flexibly stable over any field \cite[Theorem~1.3, p.~3]{BachnerUniform}.
\Cref{thm:A} makes no flexible statement. Its necessity half holds over every field of
characteristic zero (\cref{sec:converse-proof}).
The coefficient $C$ in \cref{thm:A} may depend on $k$ and $G$.

The sufficiency half of \cref{thm:A} rests on explicit coefficients for abelian groups.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
\begin{enumerate}[label=(\arabic*)]
\item For every algebraically closed field $k$ and every finitely generated abelian group $A$,
$\Pad kA{148616}$ holds, and $\Pad kA{49538}$ holds if $\Tor A\ne0$ in $k$.
\item For every algebraically closed field $k$ with $\aleph_0<\#k$ and every countable abelian
group $A$, $\Pad kA{148616}$ holds, and $\Pad kA{49538}$ holds if $\chr k=0$.
\end{enumerate}
\end{theorem}
\endgroup

In~(1) the torsion may have order divisible by $\chr k$. Let $k$ be algebraically closed. Every
abelian group $A$ that is free and finitely generated as a $\Z$-module has $\Tor A=1$, so
\cref{thm:B}~(1) gives $\Pad kA{49538}$. For $A=\Z$ and $\rho$ as in $\Pad k\Z{49538}$ the matrix
$U=\rho(1)$ satisfies $\rho(j)=U^j$ for every $j\in\Z$; hence every map $f\colon\Z\to\GL_d(k)$ with
$\rd(f(x+y),f(x)f(y))\le r$ for all $x,y\in\Z$ has some $U\in\GL_d(k)$ with $\rd(f(j),U^j)\le49538r$
for every $j\in\Z$.
On $\Z/2\Z$ over $\C$, the map $f$ with $f(0)=\mathrm{diag}(4,1)$ and $f(1)=\mathrm{diag}(2,2)$
satisfies $\rd(f(x+y),f(x)f(y))\le1$ for all $x,y$, and every homomorphism $\rho\colon\Z/2\Z\to\GL_2(\C)$
has $\rd(f(1),\rho(1))=2$; so $\Pad\C{\Z/2\Z}1$ fails.
In the version of 15 April 2026 Bachner records that it is not known whether $\Z$ is uniformly
stable over any field \cite[Remark~2.3, p.~9]{BachnerUniform}. Over every algebraically closed field
$k$ the answer is positive: for every real $\varepsilon>0$, every $d\in\N$ and every map
$f\colon\Z\to\GL_d(k)$ with $\rd(f(x+y),f(x)f(y))\le\varepsilon d/49539$ for all $x,y\in\Z$ there is
a homomorphism $\rho\colon\Z\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le\varepsilon d$ for every
$x\in\Z$, and $\Nst k\Z$ holds.
Over $\Q$, over every finite field and over every field $k$ whose algebraic closure has infinite
dimension over $k$, $\Nst k\Z$ fails, and $\Pst k\Z C$ and $\Pad k\Z C$ fail for every $C\in\N$
(\cref{cor:Z-negative}).
For diagonal complex matrices, Draisma, Eggermont, Seynnaeve, Tairi and Ventura note that their
theorem on quasihomomorphisms from $\Z$ into $\Q^n$ with the Hamming metric, which they extend to
every torsion-free abelian group in place of $\Q$, shows that $\Z$ is uniformly stable with a linear
estimate \cite[Theorem~1.6, Corollary~1.8, p.~844, and Remark~1.9, p.~845]{DraismaQuasi}. Bachner
also distinguishes a modulus for each group from a modulus for a family \cite[Remark~2.4,
p.~9]{BachnerUniform}; \cref{thm:B} gives one coefficient for all finitely generated abelian groups.

Induction transfers repair to groups with an abelian subgroup of finite index.

\needspace{9\baselineskip}
\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
Let $k$ be an algebraically closed field, $G$ a group and $H$ an abelian subgroup of $G$ with
$\gindex GH\ne0$.
\begin{enumerate}[label=(\arabic*)]
\item For every $C\in\N$, if $\Pst kHC$ holds, then $\Pst kG{(9C+20)\gindex GH}$ holds.
\item If $H$ is finitely generated, then $\Pst kG{1337564\gindex GH}$ holds, and
$\Pst kG{445862\gindex GH}$ holds if $\chr k=0$ or $\Tfo H\ne0$ in $k$.
\item If $H$ is countable and $\aleph_0<\#k$, then $\Pst kG{1337564\gindex GH}$ holds, and
$\Pst kG{445862\gindex GH}$ holds if $\chr k=0$.
\end{enumerate}
\end{theorem}
\endgroup

For finite groups over $\C$, Mallahi-Karai and Mohammadi Yekta prove repair with coefficient
$\card G^2$, with strict inequalities in the normalised form
\cite[Proposition~6.2, pp.~19--20]{MallahiKaraiYekta}, and ask whether the dependence on the
order can be weakened for families \cite[Remark~6.3, p.~20]{MallahiKaraiYekta}. The bound
$\Pst kG{\card G^2}$ holds for every finite group over every field (\cref{prop:finite-groups}). Let $k$
be algebraically closed. Every finite abelian group $A$ satisfies $\Pad kA{148616}$, and
$\Pad kA{49538}$ if $\card A\ne0$ in $k$, since $\Tor A=\card A$ (\cref{thm:B}). For every
$b\in\N$, every group $G$ with a finitely generated abelian subgroup $H$ such that
$0\ne\gindex GH\le b$ satisfies $\Pst kG{1337564b}$, and $\Pst kG{445862b}$ if $\chr k=0$ or
$\Tfo H\ne0$ in $k$; if $\aleph_0<\#k$, the same holds for a countable abelian subgroup $H$, with
$445862b$ if $\chr k=0$ (\cref{thm:C}).
For the normalised Hilbert--Schmidt distance a common modulus for countable groups with an abelian
subgroup of index at most a fixed number is stated by Akhtiamov and Dogon \cite[Corollary~1.7,
p.~2]{AkhtiamovDogon}.

What do tests on a finite interval say about a near representation of $\Z$? Over every field $k$,
\cref{thm:D} in \cref{sec:powers} shows that a near multiplicative map on $\{0,\dots,n\}$ whose
value at one is close to the identity stays uniformly close to the identity on that interval: since
the hypotheses of \cref{thm:D}~(1) for $n$ contain those for every $j\le n$, a map
$f\colon\N\to\GL_d(k)$ with $\rd(f(a+b),f(a)f(b))\le r$ whenever $a+b\le n$ and $\rd(f(1),I)\le s$
satisfies $\rd(f(j),I)\le7510\max(r,s)$ for every $j\le n$. Applied to $j\mapsto U^{-j}V^j$, this
controls all differences $U^j-V^j$ with $0\le j\le n$ by the corresponding triangle of mixed
commutator tests: $U,V\in\GL_d(k)$ with $\rd(U,V)\le s$ and $\rd(U^aV^b,V^bU^a)\le r$ whenever
$a+b\le n$ satisfy $\rd(U^j,V^j)\le7510\max(r,s)$ for every $j\le n$.

\paragraph{Earlier work on the method.} Notes of 14 December 2026 in
\texttt{SauersML/group-approximation} are the direct predecessors of the constructions. The table
lists, for each, its setting, what it states with its place, and the statements of this paper that
treat the same step; $\epsilon$ is the mean defect and $a$ the uniform defect.

\medskip
\needspace{14\baselineskip}
\begin{center}\small
\begin{tabular}{@{}p{0.12\textwidth}p{0.2\textwidth}p{0.44\textwidth}p{0.13\textwidth}@{}}
\toprule
Source & Setting & Statement & Here \\
\midrule
maseh87 & finite abelian groups over $\C$; over infinite splitting fields of characteristic zero or prime
to the order &
a representation of the same size within $97\epsilon$ in mean, by a generic element of the regular
algebra, common exceptional spaces by differentiation and a grading by blocks
\cite[lines~3 and~14--38]{MasehSign}; within $25\epsilon$ in mean and within the largest defect plus
$50\epsilon$ at every element \cite[lines~29--43]{MasehFinite} &
\cref{thm:B}, \cref{lem:differentiation,prop:selection} \\
SauersML & countable abelian groups over $\C$, normalised scalar multipliers &
an exact projective action $\eta$ on a space $W$ and a map $J$ with $\abs{\dim W-m}$, $\dim\ker J$
and every $\rk(\eta(g)J-JT(g))$ bounded by $136a$, $136a$ and $1090a$, by a generic pencil, a common
compression, Hankel ranks and compactness \cite[line~3; proof at lines~5--45]{SauersCountable} &
\cref{thm:B}, \cref{lem:conversion} \\
SauersML & over $\C$, normalised scalar multipliers; finite boxes in $\Z^2$ &
an invariant graph within twice the mean commutator rank (line~8); compression before grading for
the whole Hankel array (line~9); if the zero coefficient is the identity, the errors of the graded
compressed identity sum to at most twice the graph distance (line~12); equal
successive Hankel ranks give a factorisation through shifts (line~24) \cite{SauersHankel} &
\cref{prop:selection,lem:filtered,lem:flat} \\
SauersML & finite groups over $\C$, twisted inputs, mean errors, change of dimension &
$S(G)\lesssim\gindex GH(1+S(H))$ for every subgroup $H$, by induction and stacked maps
\cite[line~13]{SauersTransfer}, where $S(G)$ is a linear flexible constant uniform over normalised
scalar cocycles on $G$ \cite[line~33]{SauersNonabelian} &
\cref{thm:C} \\
\bottomrule
\end{tabular}
\end{center}
\medskip

The subspace estimates of \cref{sec:graphs} are compared with earlier ones there.

\paragraph{Two obstacles.} The exceptional kernels of different elements can be quite different,
and summing the errors over a box of size $m$ would put $m$ into the coefficient. \Cref{sec:graphs}
avoids this with two estimates on almost invariant subspaces: a global one that finds an invariant
subspace without averaging over the group, and a local one whose change under a translation is of
order $1/m$. Correcting one matrix with indeterminate coefficients, the product rule leaves a fixed
right factor in one error and a fixed left factor in the other, so the same two triangular maps
remove the errors of every entry of one Hankel array, whose rank is paid once before a character is
chosen (\cref{sec:hankel}). The second obstacle is the fixed dimension. A rank plateau, where the Hankel
array one layer further out has rank at most that of the inner one, yields commuting invertible
shifts in dimension equal to the rank of the outer array (\cref{lem:flat}), and \cref{lem:dimension} returns to
dimension $d$; relations of order divisible by $\chr k$ are
made trivial on one subquotient near the diagonal of a free cover, without dividing by that order
(\cref{sec:abelian}); induction enlarges the space, and \cref{sec:transfer} bounds how far invariant
subspaces can jump in dimension. Conversely, losing one dimension can prevent repair:
\cref{sec:converse} detects an irreducible representation that does not fit into one dimension less
and completes \cref{thm:A}. \Cref{sec:powers} proves \cref{thm:D} independently, by comparing a
perturbed cyclic shift with the exact one.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0163}{\texttt{B0163}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:B,thm:C,thm:A,thm:D} are the
results \texttt{R0401}, \texttt{R0402}, \texttt{R0403} and \texttt{R0404}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0052/lean}{\texttt{papers/P0052/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Rank conventions, almost invariant subspaces and graphs}\label{sec:defs}


Throughout, $k$ is a field, $\N$ contains $0$ and $\nset d=\{0,\dots,d-1\}$. Matrices act on
columns. $\Mat d(k)$ is the ring of matrices over $k$ with rows and columns indexed by $\nset d$, and
$\GL_d(k)$ is its group of units; a difference of units is taken after passing to the underlying
matrices. We write $\rkn X=\rk X\in\N$, and $\rd(X,Y)=\rkn{X-Y}$; for square matrices $X,Y$ of
the same size, $\comm XY=XY-YX$. For a real number $x$ we put $\pos x=\max(x,0)$; a difference
$p-d$ of natural numbers that is used as a natural number is written $\pos{p-d}$. Except in the
polynomial compactness argument of \cref{thm:countable}, dimensions of vector spaces in the
argument are finite. Matrix rank denotes the dimension of the image, including for a matrix with
infinitely many rows and finitely many columns. For subspaces $E,F$ of one space put
\[
\dplus EF=\dim E-\dim(E\cap F),\qquad \sdist EF=\dplus EF+\dplus FE ,
\]
the directed loss and the symmetric distance. The graph of a linear map $X\colon V\to W$ is
$\graph X=\{(v,Xv):v\in V\}\subseteq V\oplus W$.

We use the following facts on ranks. Let $m,n,o$ be sets, $n$ and $o$ finite, and let matrices
have entries in $k$ unless stated otherwise. \rfact1 For $A,B,C\in k^{m\times n}$:
$\rkn{A+B}\le\rkn A+\rkn B$, $\rkn{-A}=\rkn A$, $\rkn{A-B}\le\rkn A+\rkn B$,
$\rd(A,B)=\rd(B,A)$ and $\rd(A,C)\le\rd(A,B)+\rd(B,C)$. \rfact2 For $A,C\in k^{m\times n}$ and
$B,D\in k^{n\times o}$: $\rkn{AB}\le\min(\rkn A,\rkn B)$ and $\rkn{AB-CD}\le\rd(A,C)+\rd(B,D)$.
\rfact3 If $A\in k^{m\times n}$ and $V$ is an invertible $n\times n$ matrix, then
$\rkn{AV}=\rkn A$; if moreover $m$ is finite and $U$ is an invertible $m\times m$ matrix, then
$\rkn{UA}=\rkn A$. For invertible $n\times n$ matrices $A,B$: $\rd(A^{-1},B^{-1})=\rd(A,B)$ and
$\rd(A,I)=\rd(A^{-1},I)$. \rfact4 For every $A\in k^{n\times n}$ some invertible
$B\in k^{n\times n}$ satisfies $\rd(B,A)\le\pos{\card n-\rkn A}$. \rfact5 For
$A\in k^{m\times n}$ and $s=\rkn A$ there are $P\in k^{m\times s}$ and $Q\in k^{s\times n}$ with
$A=PQ$, where $k^{m\times s}$ has columns indexed by $\nset s$. If $m$ is finite, there are
$S\in k^{s\times m}$ and $T\in k^{n\times s}$ with $SAT=I_s$, and for every $r\in\N$,
$S\in k^{r\times m}$ and $T\in k^{n\times r}$ with $SAT=I_r$ one has $r\le\rkn A$.
\rfact6 Let $m$ be finite. For every ring homomorphism $\varphi$ from $k$ to a field,
$\rkn{\varphi(A)}=\rkn A$ for $A\in k^{m\times n}$. If $R$ is a commutative ring, $F$ a field,
$g\colon k\to R$ and $\mathrm{ev}\colon R\to k$ ring homomorphisms with
$\mathrm{ev}\circ g=\mathrm{id}_k$ and $\iota\colon R\to F$ an injective ring homomorphism, then
$\rkn{\mathrm{ev}(M)}\le\rkn{\iota(M)}$ for every $M\in R^{m\times n}$, the homomorphisms applied
entrywise. \rfact7 Rank is tested by minors: let $m$ be finite and $c\in\N$; for $A\in k^{m\times n}$, $\rkn A\le c$ if and only if
$\det(A_{\alpha(i),\beta(j)})_{i,j\in\nset{c+1}}=0$ for all maps $\alpha\colon\nset{c+1}\to m$ and
$\beta\colon\nset{c+1}\to n$.

Intersecting the kernels of the multiplicative errors gives a repair on a finite group, with a
bound depending on its order (\cref{def:stable}); over $\C$ this is the argument of
\cite[Proposition~6.2, pp.~19--20]{MallahiKaraiYekta}.

\begin{proposition}\label{prop:finite-groups}
For every field $k$ and every finite group $G$, $\Pst kG{\card G^2}$ holds.
\end{proposition}

\begin{proof}
Let $f\colon G\to\GL_d(k)$ have defect at most $r$. The common kernel $V_0$ of the $\card G^2$
matrices $f(xy)-f(x)f(y)$ is the kernel of the stacked map, so $d-\dim V_0\le\card G^2r$. It is
invariant under every $f(z)$, since $f(xy)f(z)v=f(xyz)v=f(x)f(yz)v=f(x)f(y)f(z)v$ for $v\in V_0$.
The restrictions $g(z)$ of $f(z)$ to $V_0$ are injective, hence bijective, and multiplicative, so
$g(1)=I$. Let $\rho(z)$ be $g(z)$ on $V_0$ and the identity on a complement. Then $\rho$ is a
homomorphism, and $f(z)-\rho(z)$ vanishes on $V_0$, so $\rd(f(z),\rho(z))\le d-\dim V_0$.
\end{proof}

\subsection{Almost invariant graphs and simultaneous correction}\label{sec:graphs}


For a finite set $\iota$ write $k^{\iota\times\iota}$ for the matrices over $k$ indexed by
$\iota$ and $\GL_\iota(k)$ for its units, and put $vQ=\{vq:q\in Q\}$ for a subset $Q$ of a group.
The graph of $Y$ moved by $P\oplus P$ is the graph of $PYP^{-1}$ and loses at most
$\rkn{PY-YP}$ dimensions (\cref{lem:graph}). For a whole group an almost invariant graph is close
to one invariant subspace (\cref{lem:global}), which gives exact commutation for finite groups
(\cref{lem:commuting}); for the translates of a large finite set by a finite set there are nested
spaces that the translates move only inside each other (\cref{lem:local}), which bounds the
commutators with all combinations of translates at once (\cref{lem:graph}). Differentiation
(\cref{lem:differentiation}) then corrects a whole family with one input factor $T$ and one output
factor $J$.

Polishchuk and Ryan prove that for every modular lattice of finite rank $n$, every group acting on
it by lattice automorphisms and every element $a$ with $d(a,ga)\le r$ for all $g$ there is, in their
notation, a fixed element $a_0$ with $\delta(a,a_0)\le\fl{2nr/(n+1)}$
\cite[Theorem~4.3, p.~9]{PolishchukRyan}, and with $\delta(a,a_0)\le\fl{2(n-1)r/n}$ for $n\ge1$
\cite[Remark~4.4, p.~9]{PolishchukRyan}. Ryan's Lean library proves the bound $2r$ for linear
actions of every group \cite[\texttt{almost\_invariant\_subspace\_all}, lines 731--738, with the
proof through \texttt{exists\_fixed\_of\_levels}, \texttt{exists\_fixed\_weighted} and
\texttt{exists\_fixed\_total}, lines 330--649]{RyanAllGroups}.

Let $U$ be a finite-dimensional vector space over $k$ and $G$ a group. A map
$G\times\{\text{subspaces of }U\}\to\{\text{subspaces of }U\}$, $(g,Y)\mapsto gY$, is a
\emph{subspace action} if for all $g,h\in G$ and all subspaces $Y,Z$ of $U$
\[
g(hY)=(gh)Y,\quad 1Y=Y,\quad g(Y\cap Z)=gY\cap gZ,\quad g(Y+Z)=gY+gZ,\quad \dim gY=\dim Y .
\]
If $\tau$ assigns to each $g\in G$ a linear automorphism $\tau(g)$ of $U$ such that for all
$g,h\in G$ some $c\in k$ with $c\ne0$ satisfies $\tau(gh)x=c\,\tau(g)\tau(h)x$ for every $x\in U$,
then $(g,Y)\mapsto\tau(g)Y$ is a subspace action.

\begin{lemma}\label{lem:global}
Let $U$ be a finite-dimensional vector space over $k$, $G$ a group, $(g,Y)\mapsto gY$ a subspace
action of $G$ on $U$, $W$ a subspace of $U$ and $r\in\N$ with $\dplus W{gW}\le r$ for every
$g\in G$. Then there is a subspace $L$ of $U$ with $gL=L$ for every $g\in G$ and
$\sdist WL\le2r$.
\end{lemma}

\begin{proof}
Let $n=\dim U$. For a nonempty finite list $q=(q_1,\dots,q_N)$ in $G$ and $t\ge0$ put
$F_{q,t}(X)=t\dim X-N^{-1}\sum_j\dim(X\cap q_jW)$ for subspaces $X$ of $U$. As
$(X\cap Z)+(Y\cap Z)\subseteq(X+Y)\cap Z$, we have $F_{q,t}(X+Y)+F_{q,t}(X\cap Y)\le
F_{q,t}(X)+F_{q,t}(Y)$. The function $F_{q,t}$ takes finitely many values, all at least $-n$, and
$F_{q,t}(0)=0$, so its minimum $m_{q,t}$ is attained and lies in $[-n,0]$. We call $X$ a
$c$-minimiser at level $t$ if $F_{q,t}(X)\le m_{q,t}+c$. Fix $\eta=1/(4(2r+1))$,
$\gamma=2\eta/(n+1)$, $a=\gamma/8$ and the levels $t_i=\frac12-\eta+i\gamma$ for $0\le i\le n$,
which lie in $[\frac12-\eta,\frac12+\eta]$. The sums $\sum_im_{q,t_i}$ are at most $0$; fix $q$ for
which this sum is within $a/4$ of its supremum over all nonempty lists.

Let $h\in G$ and let $q'$ be the list $q$ followed by $hq_1,\dots,hq_N$. By the laws of the action
$\dim(X\cap hq_jW)=\dim(h^{-1}X\cap q_jW)$, so $F_{q',t}(X)=\frac12\bigl(F_{q,t}(X)+F_{q,t}(h^{-1}X)\bigr)$.
At every level the new minimum is therefore at least the old one, and by the choice of $q$ the
increases at the levels $t_i$ sum to at most $a/4$. So for each $i$ a minimiser $X$ of
$F_{q',t_i}$ gives two values $F_{q,t_i}(X)$ and $F_{q,t_i}(h^{-1}X)$ that are at least
$m_{q,t_i}$ and have mean at most $m_{q,t_i}+a/4$; both are at most $m_{q,t_i}+a$, that is,
$X$ and $h^{-1}X$ are $a$-minimisers at level $t_i$.

Let $i<j$, let $X$ be a $2a$-minimiser at level $t_i$ and $Y$ one at level $t_j$. Submodularity at
level $t_i$, the bounds $F_{q,t_i}(X+Y)\ge m_{q,t_i}$ and $F_{q,t_j}(X\cap Y)\ge m_{q,t_j}$, and
$F_{q,t_j}=F_{q,t_i}+(t_j-t_i)\dim$ give $(t_j-t_i)\dplus YX\le4a$. As $4a<\gamma\le t_j-t_i$,
this forces $Y\subseteq X$. Suppose that at every level $t_i$ there are two distinct
$a$-minimisers $X_i\ne Y_i$. By submodularity $X_i+Y_i$ and $X_i\cap Y_i$ are $2a$-minimisers at
level $t_i$, and $\dim(X_i\cap Y_i)<\dim(X_i+Y_i)$. By the nesting just shown,
$X_{i+1}+Y_{i+1}\subseteq X_i\cap Y_i$ for $i<n$, so $\dim(X_i+Y_i)\ge n+1-i$ by descending
induction on $i$, and $\dim(X_0+Y_0)\ge n+1>\dim U$, which is impossible. Hence at some level
$t=t_i$ there is exactly one $a$-minimiser $L$.

For $g\in G$ the second paragraph of this proof with $h=g^{-1}$ gives an $a$-minimiser $X$ at level $t$ such
that $gX$ is one as well; so $X=L=gX$, and $gL=L$. Then $\dim(L\cap q_jW)=\dim(q_j^{-1}L\cap
W)=\dim(L\cap W)$ for every $j$, so $F_{q,t}(L)=t\dim L-\dim(L\cap W)$, while the hypothesis
gives $\dim(W\cap q_jW)\ge\dim W-r$ and so $F_{q,t}(W)\le t\dim W-\dim W+r$. From
$F_{q,t}(L)\le m_{q,t}+a\le F_{q,t}(W)+a$ we obtain $t\,\dplus LW+(1-t)\dplus WL\le r+a$. As
$t,1-t\ge\frac12-\eta$ and $a\le\frac1{16}$, this gives
$(\frac12-\eta)\sdist WL\le r+a<r+\frac14=(\frac12-\eta)(2r+1)$, so $\sdist WL\le2r$.
\end{proof}

\begin{lemma}\label{lem:local}
Let $U$ be a finite-dimensional vector space over $k$, $G$ a group, $(g,Y)\mapsto gY$ a subspace
action of $G$ on $U$ and $W$ a subspace of $U$. Let $Q\subseteq G$ be finite and nonempty, $\rho\in\N$ with $\dplus W{uW}\le\rho$ for every $u\in Q$, $P\subseteq G$ finite and
$\delta\in\R$ with $0<\delta\le1/16$ and $\card{vQ\setminus Q}\le\delta\card Q$ for every $v\in P$.
Then there are subspaces $L_-\subseteq L\subseteq L_+$ of $U$ with $L_-\subseteq vL\subseteq L_+$
for every $v\in P$,
\[
3\sdist WL\le16\rho\qquad\text{and}\qquad\dim L_+-\dim L_-\le256\rho\delta .
\]
\end{lemma}

\begin{proof}
For $t\in\R$ and a subspace $Y$ put $A(Y)=\card Q^{-1}\sum_{u\in Q}\dim(Y\cap uW)$ and
$F_t(Y)=t\dim Y-A(Y)$. As in the proof of \cref{lem:global}, $F_t$ is submodular, and it takes
finitely many values. Let $L_t$ be a minimiser of $F_t$ of largest dimension. For every minimiser
$Y$, $F_t(L_t+Y)\le F_t(L_t)+F_t(Y)-F_t(L_t\cap Y)\le F_t(Y)$, so $L_t+Y=L_t$ and $L_t$ contains
every minimiser of $F_t$.

Let $\Phi_1,\Phi_2$ be real functions on subspaces, $\Phi_2$ submodular, with
$\Phi_1(Z)-\Phi_1(Y)<\Phi_2(Z)-\Phi_2(Y)$ whenever $Y\subsetneq Z$. If $X_i$ minimises $\Phi_i$,
then $X_2\subseteq X_1$: otherwise $X_1\subsetneq X_1+X_2$ and
$\Phi_1(X_1+X_2)-\Phi_1(X_1)<\Phi_2(X_1+X_2)-\Phi_2(X_1)\le\Phi_2(X_2)-\Phi_2(X_1\cap X_2)\le0$.
With $\Phi_1=F_t$, $\Phi_2=F_{t'}$ this gives $L_{t'}\subseteq L_t$ for $t<t'$.

Let $v\in P$ and $Y\subseteq Z$. For every $u$,
$0\le\dim(Z\cap uW)-\dim(Y\cap uW)\le\dim Z-\dim Y$, since $(Z\cap uW)/(Y\cap uW)$ embeds in
$Z/Y$. By the laws of the action $\dim(v^{-1}Y\cap uW)=\dim(Y\cap vuW)$, so
$A(v^{-1}Z)-A(v^{-1}Y)$ is the average of these increments over $vQ$ instead of $Q$. As
$\card{Q\setminus vQ}=\card{vQ\setminus Q}\le\delta\card Q$,
\[
\bigl|\bigl(A(v^{-1}Z)-A(v^{-1}Y)\bigr)-\bigl(A(Z)-A(Y)\bigr)\bigr|\le\delta(\dim Z-\dim Y).
\]
The function $Y\mapsto F_t(v^{-1}Y)$ is minimised by $vL_t$, and it is submodular because the
action preserves sums and intersections. The comparison with $\Phi_1(Y)=F_t(v^{-1}Y)$,
$\Phi_2=F_{t+2\delta}$, and then with $\Phi_1=F_{t-2\delta}$, $\Phi_2(Y)=F_t(v^{-1}Y)$, applies,
since in both cases the increments differ by at least $2\delta-\delta>0$ times $\dim Z-\dim Y$.
Hence $L_{t+2\delta}\subseteq vL_t\subseteq L_{t-2\delta}$.

For $u\in Q$ and every $Y$, the inequality
$\dim(X_1\cap X_2)+\dim(X_2\cap X_3)\le\dim(X_1\cap X_3)+\dim X_2$, applied to $(Y,uW,W)$ and $(Y,W,uW)$ with
$\dim uW=\dim W$, gives $\abs{\dim(Y\cap uW)-\dim(Y\cap W)}\le\rho$. So $A(L_t)\le\dim(L_t\cap
W)+\rho$ and $A(W)\ge\dim W-\rho$, and $F_t(L_t)\le F_t(W)$ gives
$t\,\dplus{L_t}W+(1-t)\dplus W{L_t}\le2\rho$. Hence $c\,\sdist W{L_t}\le2\rho$ whenever $0\le
c\le t\le1-c$.

Let $N=\fl{1/(16\delta)}+1$ and $b_i=\frac38-2\delta+4\delta i$ for $0\le
i\le N$. Since $4\delta N\le\frac14+4\delta$ and $\delta\le\frac1{16}$, all $b_i$ lie in
$[\frac14,\frac34]$, and the case $c=\frac14$ gives $\dim L_{b_0}\le\dim W+8\rho$ and $\dim
L_{b_N}\ge\dim W-8\rho$. The $N$ drops $\dim L_{b_i}-\dim L_{b_{i+1}}$ sum to at most $16\rho$, so
one of them is at most $16\rho/N\le256\rho\delta$, as $N>1/(16\delta)$. Put $L_+=L_{b_i}$,
$L=L_{b_i+2\delta}$ and $L_-=L_{b_{i+1}}=L_{b_i+4\delta}$. Monotonicity gives $L_-\subseteq
L\subseteq L_+$, the translate comparison at $t=b_i+2\delta$ gives $L_-\subseteq vL\subseteq L_+$,
and $\frac38\le b_i+2\delta\le\frac58$, because $4\delta i\le4\delta(N-1)\le\frac14$; so
$\frac38\sdist WL\le2\rho$, that is, $3\sdist WL\le16\rho$.
\end{proof}

The comparison of a graph with its translates follows Kazhdan and Polishchuk
\cite[\S2.2]{KazhdanPolishchuk}.

\begin{lemma}\label{lem:graph}
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be finite, $Y\in k^{\iota\times\iota}$, $P\in\GL_\iota(k)$ and
$W=\graph Y\subseteq k^\iota\oplus k^\iota$. Then $\dplus W{(P\oplus P)W}\le\rkn{PY-YP}$.
\item Let $V$ be finite dimensional, $X,Y\colon V\to V$ linear and $L\subseteq L'$ subspaces of
$V\oplus V$ with $(Y\oplus Y)L\subseteq L'$. Then
$\rkn{YX-XY}+2\dim(\graph X\cap L)\le\dim V+\dim L'$.
\item Let $\iota$ be finite, $G$ a group, $\tau\colon G\to\GL_\iota(k)$ a homomorphism,
$X\in k^{\iota\times\iota}$, $\rho\in\N$, $Q\subseteq G$ finite and nonempty with
$\rkn{\tau(q)X-X\tau(q)}\le\rho$ for every $q\in Q$, and $P\subseteq G$ finite with
$\card{vQ\setminus Q}\le\card Q/128$ for every $v\in P$. Then for every map $a\colon G\to k$ and
$S=\sum_{v\in P}a(v)\tau(v)$, $\rkn{XS-SX}\le8\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $(P\oplus P)W=\graph(PYP^{-1})$; for matrices $Y,Z$, $\graph Y\cap\graph Z$ is the image of
$\ker(Y-Z)$ under $x\mapsto(x,Yx)$, of dimension $\card\iota-\rkn{Y-Z}$; and
$(Y-PYP^{-1})P=-(PY-YP)$. As $\dim W=\card\iota$, $\dplus W{(P\oplus P)W}=\rkn{PY-YP}$.

(b) The first projection $E$ of $\graph X\cap L$ has dimension $e=\dim(\graph X\cap L)$. For
$(x,Xx)\in L$, $(Yx,YXx)\in L'$ and $(Yx,XYx)\in\graph X$, so $YX-XY$ maps $E$ into
$F=\{w:(0,w)\in L'+\graph X\}$. As $0\oplus F$ lies in $L'+\graph X$ and meets $\graph X$ only in $0$,
$\dim F\le\dim L'-\dim(L'\cap\graph X)\le\dim L'-e$. If a linear map $M$ on $V$ maps $E$ into $F$,
then $\rkn M+\dim E\le\dim V+\dim F$, since $M(V)=M(E)+M(C)$ for a complement $C$ of $E$. Hence
$\rkn{YX-XY}+e\le\dim V+\dim L'-e$.

(c) Let $G$ act on subspaces through $\tau(g)\oplus\tau(g)$, a subspace action as before
\cref{lem:global} with $c=1$. By (a), $W=\graph X$ satisfies $\dplus W{qW}\le\rho$ for $q\in Q$, and \cref{lem:local}
with $\delta=1/128$ gives $L_-\subseteq L\subseteq L_+$. Each $\tau(v)\oplus\tau(v)$, $v\in P$, maps
$L$ into $L_+$, hence so does $S\oplus S$. By (b) with $Y=S$, $L'=L_+$, and as
$\dim W=\card\iota$ and $\dim L\ge\dim L_-$,
\[
\rkn{XS-SX}\le\sdist WL+\dim L_+-\dim L_-\le\tfrac{16}3\rho+2\rho\le8\rho .
\]
\end{proof}

The passage from an invariant subspace near the graph to an equivariant operator, through
invariant complements, is that of the proof of \cite[Lemma~2.1, pp.~3--4]{KazhdanPolishchuk}.

\begin{lemma}\label{lem:commuting}
Let $\iota$ be finite, $G$ a finite group with $\card G\ne0$ in $k$,
$\tau\colon G\to\GL_\iota(k)$ a homomorphism, $Y\in k^{\iota\times\iota}$ and $c\in\N$ with
$\rkn{\tau(g)Y-Y\tau(g)}\le c$ for every $g\in G$. Then there is $X\in k^{\iota\times\iota}$ with
$\tau(g)X=X\tau(g)$ for every $g\in G$ and $\rd(X,Y)\le2c$.
\end{lemma}

\begin{proof}
Under $\tau(g)\oplus\tau(g)$, $W=\graph Y$ has $\dplus W{gW}\le c$ by \cref{lem:graph}(a), so
\cref{lem:global} gives an invariant $\Lambda$ with $\sdist W\Lambda\le2c$. Averaging a projection
over $G$, which is possible as $\card G\ne0$ in $k$, gives invariant complements of invariant
subspaces inside invariant subspaces. Let $\Lambda'$ be one of the vertical part
$K=\Lambda\cap(0\oplus k^\iota)$ in $\Lambda$, $D$ the first projection of $\Lambda'$, on which it
is injective, and $D'$ one of $D$ in $k^\iota$; put $X(x+x')=y$ for $(x,y)\in\Lambda'$, $x'\in D'$.
Then $X$ commutes with $\tau$, as $\Lambda'$, $D$, $D'$ are invariant. With $e=\dim(\Lambda\cap W)$, splitting $(x,Yx)\in\Lambda$ along
$K\oplus\Lambda'$ shows that $X-Y$ maps the $e$-dimensional first projection of $\Lambda\cap W$
into the second projection of $K$, while $\dim K\le\dim\Lambda-e$. The rank inequality in the
proof of \cref{lem:graph}(b) gives $\rkn{X-Y}\le\card\iota+\dim\Lambda-2e=\sdist W\Lambda\le2c$.
\end{proof}

In the following lemma the factors $T$ and $J$, which carry the exceptional spaces of the
corrections $X_u-B_u$, are the same for all $u\in P$; only $E_u$ and $F_u$ depend on $u$.

\begin{lemma}\label{lem:differentiation}
Let $k$ be an infinite field, $\sigma$ a set, $K=k(t_v:v\in\sigma)$ the field of fractions of the
polynomial ring in the variables $t_v$, $\iota$ finite, $G$ a finite group with $\card G\ne0$ in
$k$, $\tau\colon G\to\GL_\iota(k)$ a homomorphism, $P\subseteq\sigma$ finite,
$B\colon\sigma\to k^{\iota\times\iota}$ and $c\in\N$. Suppose that
$\tilde B=\sum_{v\in P}t_vB_v\in K^{\iota\times\iota}$ satisfies
$\rkn{\tau(g)\tilde B-\tilde B\tau(g)}\le c$ for every $g\in G$, the rank taken over $K$. Then
there are $s\in\N$ with $s\le2c$, $J\in k^{\iota\times\nset s}$, $T\in k^{\nset s\times\iota}$ and
maps $X\colon\sigma\to k^{\iota\times\iota}$, $E\colon\sigma\to k^{\iota\times\nset s}$,
$F\colon\sigma\to k^{\nset s\times\iota}$ such that for every $u\in P$, $\tau(g)X_u=X_u\tau(g)$ for
every $g\in G$ and $X_u-B_u=E_uT+JF_u$.
\end{lemma}

\begin{proof}
Correct $\tilde B$ over $K$ to $\tilde X$ by \cref{lem:commuting} and factor $\tilde X-\tilde
B=J'T'$ through $K^s$, $s=\rd(\tilde X,\tilde B)\le2c$ \rfact5. The derivation
$\partial_u=\partial/\partial t_u$ of the polynomial ring extends to $K$ by $\partial_u(p/q)=(q\,\partial_up-p\,\partial_uq)/q^2$, independently
of the representation; it is additive, obeys the product rule, kills $k$, and
$\partial_u\tilde B=B_u$. Entrywise, $\partial_u\tilde X$ commutes with $\tau$ and
\[
\partial_u\tilde X-B_u=(\partial_uJ')\,T'+J'\,(\partial_uT')\qquad(u\in P).
\]
The product of the denominators of the finitely many entries of these matrices and of $J'$, $T'$ is
a nonzero polynomial, so, $k$ being infinite, it is nonzero at some $x_0\in k^\sigma$. Evaluation
at $x_0$ is a ring homomorphism fixing $k$ on the fractions $p/q$ with $q(x_0)\ne0$, and it gives $X_u$,
$J$, $T$, $E_u$, $F_u$ for $u\in P$. Extend $X_u,E_u,F_u$ by zero outside $P$. Only the entries for
$u\in P$ are included in the product of denominators, so infinitely many indeterminates cause no
difficulty.
\end{proof}

\section{The abelian pencil and Hankel estimate}\label{sec:hankel}


For a map $g$ of defect at most $H$ on $\Z^\ell\times F$ we construct $Z$ for which the excess of its
Hankel rank over $d$, its error at zero and its mean distance from $g$ on the box have sum at most
$774H$; \cref{sec:flat} builds a representation from it. For $\ell\in\N$ and a finite abelian
group $F$ put $A=\Z^\ell\times F$. For $j\in\N$ the box $\bx j\subseteq A$ consists of the
$(c,\varphi)$ with $\abs{c_i}\le j$ for every $i<\ell$; thus $\card{\bx j}=(2j+1)^\ell\card F$,
$0\in\bx j$ and $\bx a+\bx b\subseteq\bx{a+b}$. For a set $\Gamma$ with an addition, a finite
$Q\subseteq\Gamma$, a finite set $n$ and $Z\colon\Gamma\to k^{n\times n}$, the Hankel matrix
$\Hank QZ\in k^{(Q\times n)\times(Q\times n)}$ has the block $Z(a+b)$ in position $(a,b)$, and
$\Hank jZ=\Hank{\bx j}Z$. For a finite abelian group $K$, $x\in K$ and $D\colon K\to k^{n\times n}$,
the block translation $\Sh xD\in k^{(n\times K)\times(n\times K)}$ has the block $D_z$ in position
$(z+x,z)$ and zero blocks elsewhere, and $\Sh xD\,\Sh y{D'}=\Sh{x+y}{z\mapsto D_{z+y}D'_z}$. For a single
matrix $c\in k^{n\times n}$ we write $\Sh xc$ for the block translation with constant coefficient
$c$, and $S_x=\Sh xI$; then $x\mapsto S_x$ is a representation of $K$.

For a matrix $N$ with rows and columns indexed by $\nset m\times n$ we write $N_{ij}\in k^{n\times n}$
for its blocks; $N$ is block upper triangular if $N_{ij}=0$ whenever $j<i$.

\begin{lemma}\label{lem:filtered}
Let $k$ be a field, $m\in\N$, $n,V,S$ finite sets, $\Gamma$ a set with a binary operation $+$ and
$Q_*\subseteq\Gamma$ finite. Let $Y\colon\Gamma\to k^{(\nset m\times n)\times(\nset m\times n)}$
take block upper triangular values, and let $U\colon\Gamma\to k^{(\nset m\times n)\times V}$,
$W\colon\Gamma\to k^{V\times(\nset m\times n)}$, $T\in k^{S\times(\nset m\times n)}$ and
$J\in k^{(\nset m\times n)\times S}$ be such that for all $a,b\in Q_*$ there are
$E\in k^{(\nset m\times n)\times S}$ and $F\in k^{S\times(\nset m\times n)}$ with
\[
Y(a+b)=U(a)W(b)+ET+JF .
\]
Then there are $p_i,q_i\in k^{n\times n}$ for $i\in\nset m$ with
\[
\sum_i\rkn{I-p_i}\le\rkn T,\qquad\sum_i\rkn{I-q_i}\le\rkn J,\qquad
\sum_i\rkn{\Hank{Q_*}{u\mapsto q_iY(u)_{ii}p_i}}\le\card V .
\]
\end{lemma}

\begin{proof}
For $t\le m$ let $\Phi_t\subseteq k^{\nset m\times n}$ consist of the vectors vanishing on every
block $j\ge t$, and put $N_0=\ker T$. Let $G_i\subseteq k^n$ be the image of $N_0\cap\Phi_{i+1}$
under restriction to block $i$. This restriction has kernel $N_0\cap\Phi_i$ on
$N_0\cap\Phi_{i+1}$, so $\dim(N_0\cap\Phi_{i+1})=\dim(N_0\cap\Phi_i)+\dim G_i$ and
$\sum_i\dim G_i=\dim N_0$. Choose a complement $\Lambda_i$ of $G_i$ in $k^n$ and let $\mathrm{pr}_i$ be
the projection onto $G_i$ along $\Lambda_i$. For $i\in\nset m$ and $y\in n$ choose
$v_{i,y}\in N_0\cap\Phi_{i+1}$ whose block $i$ is $\mathrm{pr}_i(e_y)$, and let $P_0$ be the matrix
with column $(i,y)$ equal to $v_{i,y}$. Then $TP_0=0$, $P_0$ is block upper triangular because
$v_{i,y}\in\Phi_{i+1}$, and the column $y$ of $I-(P_0)_{ii}$ is $e_y-\mathrm{pr}_i(e_y)\in\Lambda_i$. With
$p_i=(P_0)_{ii}$,
\[
\sum_i\rkn{I-p_i}\le\sum_i(\card n-\dim G_i)=m\card n-\dim\ker T=\rkn T .
\]
The same construction applied to the transpose of $J$, with the order of the blocks reversed, and
transposed back gives a block upper triangular $R_0$ with $R_0J=0$ and, for $q_i=(R_0)_{ii}$,
$\sum_i\rkn{I-q_i}\le\rkn J$; reversal and transposition each turn block upper triangular matrices
into block lower triangular ones and permute and transpose the diagonal blocks.

Let $N$ be the matrix with rows and columns indexed by $\nset m\times(Q_*\times n)$ whose entry in
position $((i,(a,x)),(j,(b,y)))$ is the entry $((i,x),(j,y))$ of $R_0Y(a+b)P_0$. Since $TP_0=0$ and
$R_0J=0$, $R_0Y(a+b)P_0=(R_0U(a))(W(b)P_0)$, so $N$ factors through $k^V$ and $\rkn N\le\card V$. The
products $R_0Y(u)P_0$ are block upper triangular, so $N$ is block upper triangular for the first index,
and its diagonal block $i$ is $\Hank{Q_*}{u\mapsto q_iY(u)_{ii}p_i}$, because diagonal blocks of
block upper triangular matrices multiply. It remains to show $\sum_i\rkn{N_{ii}}\le\rkn N$. The block
diagonal part $\Delta$ of $N$ commutes with the projections onto the blocks, so
$\sum_i\rkn{N_{ii}}\le\rkn\Delta$. Over $k[t]$ let $N'$ have the block $t^{j-i}N_{ij}$ in position
$(i,j)$ for $i\le j$ and $0$ otherwise. Over $k(t)$, $N'=\Theta^{-1}N\Theta$ with $\Theta$ the
diagonal matrix with $t^i$ on block $i$, so its rank there is $\rkn N$; evaluation at $t=0$ gives
$\Delta$, and \rfact6 yields $\rkn\Delta\le\rkn N$.
\end{proof}

\begin{proposition}\label{prop:selection}
Let $k$ be an algebraically closed field, $\ell,d\in\N$, $F$ a finite abelian group whose order is
nonzero in $k$, and $g\colon A\to\GL_d(k)$ a map with $g(0)=I$. Let $H\in\N$ satisfy
$\rd(g(x+y),g(x)g(y))\le H$ for all $x,y\in A$, and let $L,b,M\in\N$ satisfy $M\ne0$ in $k$,
\[
2(b+2L)<M,\qquad \ell(b+2L)d\le MH,\qquad 129\cdot4\ell L\le 2b+1 .
\]
Then there is a map $Z\colon A\to\Mat d(k)$ with
\[
\card{\bx L}\bigl(\pos{\rkn{\Hank LZ}-d}+\rkn{Z(0)-I}\bigr)+\sum_{u\in\bx L}\rd(Z(u),g(u))
\le774H\card{\bx L}.
\]
\end{proposition}

The constant $774$ is assembled as follows. Reduction modulo $M$ replaces $A$ by a finite group
$K$ of order $m$, and translation of $K$ twisted by $g$ at centred representatives is a
representation $B$ of $K$. Its value at the residue of $u\in A$ is compared fibre by fibre with
the translation by that residue with constant coefficient $g(u)$. In one coordinate, adding
$u\in\Z$ carries at most $\abs u$ residues across an end of the centred interval. Outside the
carrying fibres the two coefficients differ by a matrix of rank at most $H$. On a carrying fibre
the bound is $d$. The choice of $M$ makes the two translations differ by rank at most $2mH$, and
the commutators of $B$ with the translations have rank at most $4mH$. \Cref{lem:graph}(c) raises this to
$32mH$ for the generic combination of the $B_v$, and \cref{lem:differentiation} corrects all
$B_v$ by $E_vT+JF_v$ with one pair $T,J$ through $k^s$, $s\le64mH$. In the character basis
\cref{lem:filtered} removes $T$ and $J$ from the whole Hankel array, so that, summed over the $m$
characters, the excess Hankel ranks, the errors at zero and the errors at each point of the box are
each at most $4s+2mH\le258mH$; the character with the least weighted total gives
$3\cdot258H=774H$.

\begin{proof}[Proof of \cref{prop:selection}]
Put $K=(\Z/M)^\ell\times F$ and $m=\card K=M^\ell\card F$, which is
nonzero in $k$. Let $\pi\colon A\to K$ reduce the integer coordinates modulo $M$, a homomorphism,
and let $\sigma\colon K\to A$ replace each residue by its representative in $(-M/2,M/2]$. As
$2(b+2L)<M$, $\pi$ is injective on $\bx{b+2L}$. Put $Q=\pi(\bx b)$ and $P=\pi(\bx{2L})$. By
Bernoulli's inequality, $(1-1/129)(2b+1+4L)^\ell\le(2b+1)^\ell$ as $129\cdot4\ell L\le2b+1$, so
$\card{\bx{b+2L}}\le(1+1/128)\card{\bx b}$. For $v=\pi v'$ with $v'\in\bx{2L}$ the set
$(v+Q)\setminus Q$ lies in the image of $(v'+\bx b)\setminus\bx b\subseteq\bx{b+2L}\setminus\bx b$,
and $\card Q=\card{\bx b}$, so
\begin{equation}
\card{(v+Q)\setminus Q}\le\card Q/128\qquad(v\in P).\tag{$\ast\ast$}
\end{equation}

Let $D_z=g(\sigma z)$ and $B_x=\Sh0D\,S_x\,\Sh0D^{-1}=\Sh x{z\mapsto D_{z+x}D_z^{-1}}$ for $x\in K$;
$B$ is a representation of $K$ on $k^{\nset d\times K}$. For $u\in A$ let $C_u$ be the set of
$z\in K$ with $\sigma(z+\pi u)\ne\sigma(z)+u$. Then $B_{\pi u}-\Sh{\pi u}{g(u)}$ is the block
translation by $\pi u$ with coefficients $D_{z+\pi u}D_z^{-1}-g(u)$, whose rank is at most the sum
of their ranks, each one-fibre summand factoring through its coefficient. For $z\notin C_u$ the
coefficient equals $(g(u+\sigma z)-g(u)g(\sigma z))g(\sigma z)^{-1}$, of rank at most $H$; for
$z\in C_u$ its rank is at most $d$. In one coordinate the residues $t$ with
$\sigma(t+c)\ne\sigma(t)+c$, for $c\in\Z$, have representatives in a half-open interval of length
$\abs c$ at an end, so there are at most $\abs c$ of them. Hence
$\card{C_u}\le\ell(b+2L)M^{\pos{\ell-1}}\card F$ for $u\in\bx{b+2L}$, and $\ell(b+2L)d\le MH$
gives $\card{C_u}d\le mH$. Since $\Sh{\pi u}{g(u)}$ commutes with every $S_x$, the commutator
$\comm{S_x}{B_{\pi u}}$ equals $\comm{S_x}{B_{\pi u}-\Sh{\pi u}{g(u)}}$. Therefore, for
$u\in\bx{b+2L}$ and $x\in K$,
\begin{equation}
\rd(B_{\pi u},\Sh{\pi u}{g(u)})\le2mH,\qquad \rkn{\comm{S_x}{B_{\pi u}}}\le4mH .\tag{$\ddagger$}
\end{equation}

Let $k(t)$ be the field of fractions of the polynomial ring $k[t_v:v\in K]$. Fix $x\in K$. Over
$k(t)$, apply \cref{lem:graph}(c) to the representation $B$, the matrix $S_x$ and the bound $4mH$,
with the nonempty set $Q$ (it contains $0$) and the set $P$: its hypotheses are ($\ast\ast$) and
the second bound of ($\ddagger$) on $Q\subseteq\pi(\bx{b+2L})$, as
$B_qS_x-S_xB_q=-\comm{S_x}{B_q}$ has the same rank \rfact1 and ranks are unchanged by
extension of the field \rfact6. Thus $\rkn{\comm{S_x}{\sum_{v\in P}t_vB_v}}\le32mH$ for every
$x\in K$. Now reverse the roles of the two representations: the translation representation
$x\mapsto S_x$ of $K$, whose order $m$ is nonzero in the infinite field $k$, commutes up to rank
$32mH$ with the generic combination of the $B_v$. \Cref{lem:differentiation} gives $s\le64mH$,
$J\in k^{(\nset d\times K)\times\nset s}$, $T\in k^{\nset s\times(\nset d\times K)}$ and, for
$v\in P$, matrices $X_v,E_v,F_v$ such that $X_v$ commutes with every $S_x$ and
\begin{equation}
X_v=B_v+E_vT+JF_v .\tag{$\ast$}
\end{equation}
For $u\in A$ let $X'_u=X_{\pi u}$ if $\pi u\in P$ and $X'_u=0$ otherwise; $X'_u$ commutes with every
$S_x$.

As $k$ is algebraically closed and $m\ne0$ in $k$, $K$ has exactly $m$ characters $K\to k^\times$;
enumerate them as $\chi_0,\dots,\chi_{m-1}$. Let $(\varepsilon_\chi)_{(i,z),j}=\delta_{ij}\chi(z)^{-1}$
and $(\varpi_\chi)_{i,(j,z)}=\delta_{ij}m^{-1}\chi(z)$ for $i,j\in\nset d$, $z\in K$. Orthogonality
of characters gives $\varpi_\chi\varepsilon_\psi=\delta_{\chi\psi}I$ and
$\sum_\chi\varepsilon_\chi\varpi_\chi=I$. So the matrix $C$ with column blocks
$\varepsilon_{\chi_i}$ is invertible, with row blocks $\varpi_{\chi_i}$ of $C^{-1}$; for $N$ on
$k^{\nset d\times K}$ the rows and columns of $C^{-1}NC$ are indexed by $\nset m\times\nset d$. For constant coefficients
$c\in\Mat d(k)$ one has $\Sh x{c}\,\varepsilon_\chi=\chi(x)\varepsilon_\chi c$, and
$\varpi_\psi S_x=\psi(x)\varpi_\psi$. If $N$ on $k^{\nset d\times K}$ commutes with every $S_x$, then
$\psi(x)\varpi_\psi N\varepsilon_\chi=\varpi_\psi NS_x\varepsilon_\chi=\chi(x)\varpi_\psi N\varepsilon_\chi$
for every $x$, so $\varpi_\psi N\varepsilon_\chi=0$ for $\psi\ne\chi$ and
$N\varepsilon_\chi=\sum_\psi\varepsilon_\psi\varpi_\psi N\varepsilon_\chi=\varepsilon_\chi(\varpi_\chi N\varepsilon_\chi)$.
Thus the block $\varpi_{\chi_i}N\varepsilon_{\chi_j}$ of $C^{-1}NC$ vanishes for $i\ne j$. In particular $C^{-1}NC$ is block upper triangular, with
diagonal blocks $\varpi_{\chi_i}N\varepsilon_{\chi_i}$, and as $N$ preserves the images of the
idempotents $\varepsilon_\chi\varpi_\chi$, whose sum is $I$,
\begin{equation}
\textstyle\sum_\chi\rkn{\varpi_\chi N\varepsilon_\chi}\le\rkn N .\tag{$\dagger$}
\end{equation}
Put $Y_u=C^{-1}X'_uC$ for $u\in A$.

Let $a,b\in\bx L$. Then $a+b\in\bx{2L}$, so $\pi(a+b)\in P$, and
$B_{\pi(a+b)}=B_{\pi a}B_{\pi b}$ together with ($\ast$) gives
\[
Y_{a+b}=(C^{-1}B_{\pi a})(B_{\pi b}C)+(C^{-1}E_{\pi(a+b)})(TC)+(C^{-1}J)(F_{\pi(a+b)}C).
\]
The values $Y_u$ are block upper triangular, so \cref{lem:filtered} applies with $n=\nset d$,
$Q_*=\bx L$, $V=\nset d\times K$, and $TC$, $C^{-1}J$ in place of $T,J$. It gives $p_i,q_i$ with
$\sum_i\rkn{I-p_i}\le s$, $\sum_i\rkn{I-q_i}\le s$ and
$\sum_i\rkn{\Hank L{u\mapsto q_i(Y_u)_{ii}p_i}}\le md$.

Let $u\in\bx L$. The block $(Y_u)_{ii}-\chi_i(\pi u)g(u)$ equals
$\varpi_{\chi_i}(X'_u-\Sh{\pi u}{g(u)})\varepsilon_{\chi_i}$, and $X'_u-\Sh{\pi u}{g(u)}$ commutes
with every $S_x$. By ($\dagger$), ($\ast$) and ($\ddagger$),
\[
\sum_i\rkn{(Y_u)_{ii}-\chi_i(\pi u)g(u)}\le\rkn{E_{\pi u}T}+\rkn{JF_{\pi u}}+\rd(B_{\pi u},\Sh{\pi u}{g(u)})\le2s+2mH .
\]
Put $Z_i(u)=\chi_i(\pi u)^{-1}q_i(Y_u)_{ii}p_i$ for $u\in A$. From
$qYp-Y=-(I-q)Yp-Y(I-p)$ we get, for $u\in\bx L$,
\[
\textstyle\sum_i\rd(Z_i(u),g(u))\le\sum_i\bigl(\rkn{I-q_i}+\rkn{I-p_i}\bigr)+2s+2mH\le4s+2mH .
\]
Since $\chi_i(\pi(a+b))=\chi_i(\pi a)\chi_i(\pi b)$, $\Hank L{Z_i}$ arises from
$\Hank L{u\mapsto q_i(Y_u)_{ii}p_i}$ by scaling the block row and the block column of $a$ by
$\chi_i(\pi a)^{-1}$, so the two have equal rank and $\sum_i\rkn{\Hank L{Z_i}}\le md$. As
$0\in\bx L$, $Z_i(0)$ is a diagonal block of $\Hank L{Z_i}$, so
$d\le\rkn{Z_i(0)}+\rkn{Z_i(0)-I}\le\rkn{\Hank L{Z_i}}+\rkn{Z_i(0)-I}$, hence
$\pos{\rkn{\Hank L{Z_i}}-d}+d\le\rkn{\Hank L{Z_i}}+\rkn{Z_i(0)-I}$. Summing over $i$ and using
$\sum_i\rkn{\Hank L{Z_i}}\le md$ and $g(0)=I$,
\[
\textstyle\sum_i\pos{\rkn{\Hank L{Z_i}}-d}\le\sum_i\rkn{Z_i(0)-I}\le4s+2mH .
\]
Let $\Omega_i=\card{\bx L}\bigl(\pos{\rkn{\Hank L{Z_i}}-d}+\rkn{Z_i(0)-I}\bigr)+\sum_{u\in\bx L}\rd(Z_i(u),g(u))$.
The last three displays give $\sum_i\Omega_i\le3(4s+2mH)\card{\bx L}$. For $i$ with $\Omega_i$ least,
$m\Omega_i\le3(4s+2mH)\card{\bx L}\le3(256+2)mH\card{\bx L}$, since $s\le64mH$. Dividing by $m>0$
shows that $Z=Z_i$ satisfies the assertion, as $3\cdot258=774$.
\end{proof}

\section{Flat realisation, descent and abelian repair}\label{sec:flat}


\Cref{prop:selection} gives a map $Z$ close to a near representation $g$ on average over a box,
whose Hankel array has rank at most $d$ plus a multiple of the defect. Here $Z$ becomes one
representation in dimension $d$ close to $g$ on a prescribed finite set. Throughout, $F$ is a
finite abelian group, $A=\Z^\ell\times F$, and $\bx j$, $\Hank jZ$ are as in \cref{sec:hankel}.
For $Q\subseteq Q'$ the array $\Hank QZ$ is a submatrix of $\Hank{Q'}Z$, so Hankel ranks grow
weakly with the box. We say that $Z\colon A\to\Mat d(k)$ has a rank plateau at $j\in\N$ if
$\rkn{\Hank{j+1}Z}\le\rkn{\Hank jZ}$; then $\Hank jZ$ and $\Hank{j+1}Z$ have the same rank.

\begin{lemma}\label{lem:flat}
Let $k$ be a field, $\ell,d,j\in\N$, $F$ a finite abelian group, $A=\Z^\ell\times F$ and
$Z\colon A\to\Mat d(k)$ with $\rkn{\Hank{j+1}Z}\le\rkn{\Hank jZ}$, and put $p=\rkn{\Hank{j+1}Z}$.
There are a homomorphism $\tau\colon A\to\GL_p(k)$, $O\in k^{d\times p}$ and
$P\in k^{p\times d}$ with $Z(u)=O\tau(u)P$ for every $u\in\bx j$.
\end{lemma}

\begin{proof}
By \rfact5, $\Hank{j+1}Z$ factors through $k^p$; cutting the factors into blocks gives
$O_a\in k^{d\times p}$ and $P_b\in k^{p\times d}$ with $Z(a+b)=O_aP_b$ for $a,b\in\bx{j+1}$. Then
$\Hank jZ=\mathcal O\mathcal P$, where $\mathcal O$ stacks the $O_a$ and $\mathcal P$ juxtaposes the
$P_b$, $a,b\in\bx j$, and $\rkn{\Hank jZ}=p$ by the hypothesis, so both factors have rank $p$:
$\Lambda\mathcal O=I$ and $\mathcal PR=I$ for some matrices $\Lambda,R$. Thus $X=Y$ whenever
$XP_b=YP_b$ for all $b\in\bx j$, and whenever $O_aX=O_aY$ for all $a\in\bx j$.

Fix $s\in\bx1$, so $b+s\in\bx{j+1}$ for $b\in\bx j$, and let $\mathcal P^s$ juxtapose the
$P_{b+s}$ and $\mathcal O^s$ stack the $O_{a+s}$, $a,b\in\bx j$. The identity
$O_aP_{b+s}=Z(a+b+s)=O_{a+s}P_b$ says $\mathcal O\mathcal P^s=\mathcal O^s\mathcal P$, so
$\mathcal P^s=\Lambda\mathcal O^s\mathcal P$, and $T_s=\mathcal P^sR$ satisfies
$T_s\mathcal P=\Lambda\mathcal O^s\mathcal PR\mathcal P=\mathcal P^s$, that is,
\[
T_sP_b=P_{b+s}\qquad(b\in\bx j,\ s\in\bx1).
\]
Then $O_aT_sP_b=Z(a+b+s)=O_{a+s}P_b$ for all $b\in\bx j$, so $O_aT_s=O_{a+s}$ for $a\in\bx j$.

For $s,t\in\bx1$ and $a,b\in\bx j$ we get $O_aT_sT_tP_b=O_{a+s}P_{b+t}=Z(a+b+s+t)$. By the
cancellation above, $T_0=I$, $T_sT_t=T_tT_s$, and $T_sT_t=T_{s+t}$ whenever $s+t\in\bx1$. For
$i\in\nset\ell$ let $e_i\in A$ have $i$th integer coordinate $1$, the others $0$, and component $0$
in $F$. Then
$a_i=T_{e_i}$ is invertible with inverse $T_{-e_i}$, the $a_i$ commute, $\varphi\mapsto
T_{(0,\varphi)}$ is a homomorphism $\chi\colon F\to\GL_p(k)$ commuting with every $a_i$, and
\[
\tau(n,\varphi)=\Bigl(\prod_{i\in\nset\ell}a_i^{n_i}\Bigr)\chi(\varphi)\qquad(n\in\Z^\ell,\
\varphi\in F),
\]
with the empty product equal to $I$, defines a homomorphism $\tau\colon A\to\GL_p(k)$.

We show $\tau(u)P_0=P_u$ for $u\in\bx j$; then $Z(u)=Z(0+u)=O_0\tau(u)P_0$, so $O=O_0$, $P=P_0$
serve. If $b$ and $b+te_i$ lie in $\bx j$, $t\in\Z$, so do all $b+me_i$ with $m$ between $0$ and
$t$, and $\abs t$ steps $T_{\pm e_i}P_{b'}=P_{b'\pm e_i}$ give $a_i^tP_b=P_{b+te_i}$. For
$u=(n,\varphi)\in\bx j$ start from $\chi(\varphi)P_0=P_{(0,\varphi)}$ and change the integer
coordinates one at a time from $0$ to $n_i$; all intermediate points lie in $\bx j$.
\end{proof}

The dimension $p$ of \cref{lem:flat} may differ from $d$. The next lemma returns to dimension $d$
at a cost of $\pos{p-d}$ in rank.

\begin{lemma}\label{lem:dimension}
Let $k$ be an algebraically closed field, $\Gamma$ an abelian group, written additively, generated
as a monoid by a finite set $S_0$, $p,d\in\N$, $n$ a finite set, $\tau\colon\Gamma\to\GL_p(k)$ a
homomorphism, $O\in k^{n\times p}$ and $P\in k^{p\times n}$. There are a homomorphism
$\tau'\colon\Gamma\to\GL_d(k)$, $O'\in k^{n\times d}$ and $P'\in k^{d\times n}$ with
\[
\rkn{O\tau(u)P-O'\tau'(u)P'}\le\pos{p-d}\qquad(u\in\Gamma).
\]
\end{lemma}

\begin{proof}
If $p\le d$, add a trivial summand $k^{d-p}$ to $\tau$ and extend $O$ and $P$ by zero; the
products do not change. Let $p>d$. The commuting matrices $\tau(s)$, $s\in S_0$, have a common
invariant subspace of every dimension $e\le p$: for $e=0$ take $0$; for $e\ge1$ they have a common
eigenvector $v$ (if the generating set is empty, the group is trivial and every subspace is
invariant; otherwise an eigenspace of one of them is invariant under the others, and successive
eigenspaces give $v$), and by induction on $p$ the preimage of a common invariant
$(e-1)$-space of the induced maps on $k^p/kv$ serves. Let $E$ be such a subspace of dimension $d$.
It is invariant under the monoid generated by the $\tau(s)$, which is $\tau(\Gamma)$. Let the columns of $E_0\in k^{p\times d}$ be a basis of $E$ and
$\Pi\in k^{d\times p}$ satisfy $\Pi E_0=I$. Invariance gives $E_0\Pi\tau(u)E_0=\tau(u)E_0$, so
$\tau'(u)=\Pi\tau(u)E_0$ is a homomorphism. With $O'=OE_0$ and $P'=\Pi P$,
\[
O\tau(u)P-O'\tau'(u)P'=O\tau(u)(I-E_0\Pi)P ,
\]
and $I-E_0\Pi$ vanishes on the $d$-dimensional range of $E_0$, so its rank is at most $p-d$.
\end{proof}

\begin{proposition}\label{prop:finite-tests}
Let $k$ be an algebraically closed field, $\ell,d,H\in\N$, $F$ a finite abelian group with
$\card F\ne0$ in $k$, $A=\Z^\ell\times F$, and $g\colon A\to\GL_d(k)$ a map with $g(0)=I$ and
$\rd(g(x+y),g(x)g(y))\le H$ for all $x,y\in A$. For every finite set $S\subseteq A$ there is a
homomorphism $\rho\colon A\to\GL_d(k)$ with $\rd(g(x),\rho(x))\le24769H$ for every $x\in S$.
\end{proposition}

\begin{proof}
If $H=0$, all $g(x+y)-g(x)g(y)$ vanish and $\rho=g$ works. Let $H\ge1$. Take $c\in\N$ with
$S\subseteq\bx c$ and put
\[
D_0=774H,\qquad w=2(d+D_0+2),\qquad c'=w+c,\qquad L=c'+2\ell c'+2,\qquad b=129\ell(4L).
\]
With $N=2(b+2L)+1+\ell(b+2L)d$ choose $M\ge N$ with $M\ne0$ in $k$ ($M=N+1$ if $\chr k=0$ and
$M=q(N+1)+1$ if $\chr k=q>0$); then $M>2(b+2L)$, $\ell(b+2L)d\le M\le MH$ and
$129\ell(4L)\le2b+1$. \Cref{prop:selection} gives $Z\colon A\to\Mat d(k)$ with
\[
\card{\bx L}\bigl(\pos{\rkn{\Hank LZ}-d}+\rd(Z(0),I)\bigr)+\sum_{u\in\bx L}\rd(Z(u),g(u))
\le774H\card{\bx L}.
\]
As $\card{\bx L}>0$, we get $\pos{\rkn{\Hank LZ}-d}+\rd(Z(0),I)\le D_0$ and
$\sum_{u\in\bx L}\rd(Z(u),g(u))\le D_0\card{\bx L}$.

Put $f(t)=\rkn{\Hank{L-w+2t}Z}$ and $n_0=d+D_0+2$; then $f(n_0)=\rkn{\Hank LZ}\le d+D_0<n_0$. If
$f(t+1)>f(t)$ for all $t<n_0$, induction gives $f(t)\ge t$ for $t\le n_0$, which is false at
$n_0$. Hence some $t<n_0$ has $f(t+1)\le f(t)$, that is, $\rkn{\Hank{j+2}Z}\le\rkn{\Hank jZ}$ for
$j=L-w+2t$, so $Z$ has a rank plateau at $j$; moreover $j+2\le L$ and $j\ge L-w=c+2\ell c'+2$.

\Cref{lem:flat} at $j$ gives $\tau,O,P$ with $p=\rkn{\Hank{j+1}Z}\le\rkn{\Hank LZ}\le d+D_0$ and
$Z(0)=OP$. \Cref{lem:dimension} with $\Gamma=A$ and $S_0=\bx1$, which generates $A$ as a monoid,
gives $\tau',O',P'$ with $\rkn{O\tau(u)P-O'\tau'(u)P'}\le\pos{p-d}\le D_0$ for every $u\in A$. At
$u=0$, $\rd(O'P',I)\le\rd(O'P',OP)+\rd(Z(0),I)\le2D_0$.

Now for every group $G$, homomorphism $\tau'\colon G\to\GL_d(k)$ and $O',P'\in\Mat d(k)$ with
$\rd(O'P',I)\le2D_0$ some homomorphism $\rho\colon G\to\GL_d(k)$ satisfies
$\rd(\rho(x),O'\tau'(x)P')\le6D_0$ for all $x$. Indeed $d\le\rkn{O'P'}+2D_0\le\rkn{P'}+2D_0$, so
\rfact4 gives a unit $J$ with $\rd(J,P')\le2D_0$; then $\rd(O'J,I)\le4D_0$, so
$\rd(J^{-1},O')\le4D_0$ as $J^{-1}-O'=-(O'J-I)J^{-1}$, and $\rho(x)=J^{-1}\tau'(x)J$ satisfies
$\rd(\rho(x),O'\tau'(x)P')\le4D_0+2D_0$ by \rfact2 and \rfact3.

Hence $\rd(\rho(u),Z(u))\le7D_0$ and $e(u)=\rd(\rho(u),g(u))\le7D_0+\rd(Z(u),g(u))$ for
$u\in\bx j\subseteq\bx L$, so $\sum_{u\in\bx j}e(u)\le8D_0\card{\bx L}$.

Let $x\in S$ and $E_x=\{u\in\bx j:u+x\in\bx j\}$. As $x\in\bx c$ and $j-c\ge L-c'$, $E_x$
contains $\bx{L-c'}$. For real $a>0$, $t\ge0$ and $0\le\varepsilon\le1$ with $\ell t\le\varepsilon a$
we have $(1-\varepsilon)(a+t)^\ell\le a^\ell$. For $\ell=0$ this is $1-\varepsilon\le1$. For
$\ell\ge1$ the hypothesis implies $0\le t/a\le1$, and Bernoulli's inequality
$(1-t/a)^\ell\ge1-\ell t/a\ge1-\varepsilon$ together with $(a-t)(a+t)\le a^2$ gives it. As
$\card{\bx m}=(2m+1)^\ell\card F$, the case $a=2(L-c')+1=4\ell c'+5$, $t=2c'$,
$\varepsilon=1/2$ gives $\card{\bx L}\le2\card{\bx{L-c'}}\le2\card{E_x}$; in particular
$E_x\ne\varnothing$. For $u\in E_x$, using $\rho(u+x)=\rho(x)\rho(u)$,
\[
(g(x)-\rho(x))g(u)=-(g(x+u)-g(x)g(u))+(g(u+x)-\rho(u+x))+\rho(x)(\rho(u)-g(u)),
\]
and $g(u)$ is invertible, so $R=\rd(g(x),\rho(x))\le H+e(u+x)+e(u)$. Summing over $E_x$, on which
$u\mapsto u+x$ is injective into $\bx j$,
\[
\card{E_x}R\le\card{E_x}H+2\sum_{u\in\bx j}e(u)\le\card{E_x}H+16D_0\card{\bx L}
\le\card{E_x}(H+32D_0).
\]
Thus $R\le H+32\cdot774H=24769H$.
\end{proof}

\subsection{Relations in positive characteristic and the proof of \texorpdfstring{\cref{thm:B}}{Theorem B}}\label{sec:abelian}


\Cref{prop:finite-tests} needs a finite factor of order nonzero in $k$. For a finitely generated
abelian group $A$, a map $f\colon A\to\GL_d(k)$ and a surjection $q\colon\Z^s\to A$ the map
$f\circ q$ needs none and is repaired by a homomorphism $\sigma$ on $\Z^s$. A relation
$t\in\ker q$ then satisfies $\rd(\sigma(t),I)\le\rd(\sigma(t),f(0))+\rd(f(0),I)$.
\Cref{prop:descent} makes $\sigma$ trivial on the whole kernel at a cost independent of the number
of relations; it applies \cref{lem:global} to the diagonal of $k^d\oplus k^d$.

\begin{proposition}\label{prop:descent}
Let $k$ be a field, $d,\beta\in\N$, $G$ a commutative group, $N\le G$ a subgroup and
$\sigma\colon G\to\GL_d(k)$ a homomorphism with $\rd(\sigma(t),I)\le\beta$ for every $t\in N$.
Then there is a homomorphism $\rho\colon G\to\GL_d(k)$ with $\rho(t)=I$ for every $t\in N$ and
$\rd(\rho(g),\sigma(g))\le2\beta$ for every $g\in G$.
\end{proposition}

\begin{proof}
Let $V=k^d$. The group $G\times N$ acts on $V\oplus V$ by
$\tau(g,t)(x,y)=(\sigma(gt)x,\sigma(g)y)$; as $G$ is commutative, $\tau$ is a homomorphism, so it
induces a subspace action as in \cref{sec:graphs}. Let $W=\{(x,x):x\in V\}$, so $\dim W=d$.
For $(g,t)$ the space $K_t=\ker(\sigma(t)-I)$ has dimension at least $d-\beta$, and for $w\in K_t$
we have $(w,w)=\tau(g,t)(\sigma(g)^{-1}w,\sigma(g)^{-1}w)$, because
$\sigma(gt)\sigma(g)^{-1}=\sigma(t)$. Hence $\{(w,w):w\in K_t\}\subseteq W\cap\tau(g,t)W$ and
$\dplus W{\tau(g,t)W}\le\beta$. By \cref{lem:global} there is a subspace $L$ with
$\tau(g,t)L=L$ for all $(g,t)$ and $\sdist WL\le2\beta$.

Applying $\tau(u,1)$ and $\tau(1,t)$, for $(x,y)\in L$, $u\in G$ and $t\in N$ we get
$(\sigma(u)x,\sigma(u)y)\in L$ and $(\sigma(t)x,y)\in L$. Put
\[
D_1=\{x:(x,y)\in L\text{ for some }y\},\qquad K_1=\{x:(x,0)\in L\}.
\]
Both are invariant under every $\sigma(u)$, $K_1\subseteq D_1$, and subtracting $(x,y)$ from
$(\sigma(t)x,y)$ gives $\sigma(t)x-x\in K_1$ for $x\in D_1$ and $t\in N$. Let $e=\dim(W\cap L)$.
The first projection is injective on $W\cap L$ with image in $D_1$, so $e\le\dim D_1$; the
spaces $K_1\oplus0$ and $W\cap L$ meet in $0$ inside $L$, so $\dim K_1+e\le\dim L$. Therefore
\[
\dim K_1+(d-\dim D_1)\le\dim L+d-2e=\sdist WL\le2\beta .
\]

Choose complements $C_1$ of $K_1$ and $E$ of $D_1$ in $V$ and put $B=C_1\cap D_1$. By the modular law
$D_1\cap(K_1+E)=K_1$, and $V=B\oplus(K_1+E)$. Let $P$ be the projection onto $B$ along $K_1+E$.
Then $Px\in D_1$ for all $x$, $P$ vanishes on $K_1$, and $x-Px\in K_1$ for $x\in D_1$. Since
$\sigma(u)Px\in D_1$, we get $P\sigma(u)Px-\sigma(u)Px\in K_1$; applying $\sigma(v)$ keeps it in
$K_1$, where $P$ vanishes, so
\[
P\sigma(v)P\sigma(u)Px=P\sigma(v)\sigma(u)Px\qquad(u,v\in G,\ x\in V).
\]
Define $\rho(u)=P\sigma(u)P+(I-P)$. As $P(P\sigma(u)Px+x-Px)=P\sigma(u)Px$, this identity
gives $\rho(v)\rho(u)x=P\sigma(vu)Px+x-Px=\rho(vu)x$, and $\rho(1)=I$; so $\rho$ is a homomorphism,
with values in $\GL_d(k)$ as $\rho(u)\rho(u^{-1})=I$. For $t\in N$, $\sigma(t)Px-Px\in K_1$, so $P\sigma(t)Px=Px$ and $\rho(t)=I$.
Finally, for $x\in D_1$,
\[
(\rho(u)-\sigma(u))x=\bigl(P\sigma(u)Px-\sigma(u)Px\bigr)+(x-Px)-\sigma(u)(x-Px)\in K_1 .
\]
A matrix mapping $D_1$ into $K_1$ has rank at most $\dim K_1+(d-\dim D_1)$, which is at most
$2\beta$ by the dimension estimate above.
\end{proof}

Bounds on finite sets pass to the whole group. Let $k$ be a field, $A$ a finitely generated
abelian group, $d,c\in\N$ and $F\colon A\to\Mat d(k)$. If for every finite $S\subseteq A$ there
is a homomorphism $\rho\colon A\to\GL_d(k)$ with $\rkn{F(x)-\rho(x)}\le c$ for every $x\in S$,
then there is a homomorphism $\rho\colon A\to\GL_d(k)$ with $\rkn{F(x)-\rho(x)}\le c$ for every
$x\in A$.
Indeed, fix a surjection $\pi\colon\Z^s\to A$ and lifts $n_x\in\pi^{-1}(x)$. In variable
matrices $X_i,Y_i$ ($i\in\nset s$) let $\Pi(n)$ be the ordered product of the $X_i^{n_i}$, with
$Y_i^{-n_i}$ for $n_i<0$, and impose $X_iY_i=Y_iX_i=I$, $X_iX_j=X_jX_i$, $\Pi(n)=I$ for
$n\in\ker\pi$ and the vanishing of the minors of size $c+1$ of $F(x)-\Pi(n_x)$ \rfact7. The $\rho$
of a finite set solves the equations indexed by it at $X_i=\rho(\pi(e_i))$, $Y_i=X_i^{-1}$. By
Hilbert's basis theorem the ideal of all equations is generated by finitely many of them. These
involve finitely many $x$, and the point given by the $\rho$ of this finite set solves them, hence
every equation; there the $X_i$ are commuting units and $\Pi=\rho\circ\pi$ for a homomorphism
$\rho$. For a countable abelian group $A$, an uncountable algebraically closed field $k$ and $C\in\N$,
\cref{thm:countable} passes $\Pad kAC$ from the subgroups generated by finite sets to the whole
group.

\begin{theorem}\label{thm:countable}
Let $k$ be an algebraically closed field with $\aleph_0<\#k$, let $A$ be a countable abelian group
and $C\in\N$. If $\Pad k{\langle s\rangle}C$ holds for the subgroup $\langle s\rangle$ generated by
every finite subset $s\subseteq A$, then $\Pad kAC$ holds.
\end{theorem}

\begin{proof}
Let $f\colon A\to\GL_d(k)$ have defect at most $r$. In indeterminates $X_{x,i,j}$ ($x\in A$,
$i,j\in\nset d$), with $X_x=(X_{x,i,j})_{i,j}$, consider the countably many polynomials formed by
the entries of $X_{x+y}-X_xX_y$ and of $X_0-I$ and the minors of size $Cr+1$ of $f(x)-X_x$
($x,y\in A$). Finitely many of them involve only a finite set $s$ of group elements, and the
homomorphism on $\langle s\rangle$ within $Cr$ of $f$ given by the hypothesis, extended by $0$,
is a common zero of them by \rfact7. So the ideal they generate is proper; let $M$ be a maximal
ideal containing it and $K=k[X]/M$. The monomials span $K$, so $\dim_kK\le\aleph_0$. If some
$z\in K$ were transcendental over $k$, the $(z-c)^{-1}$, $c\in k$, would be linearly independent
(a relation, after clearing denominators, gives a polynomial in $z$ that is nonzero at each pole),
against $\aleph_0<\#k$. So $K$ is algebraic over $k$, hence $K=k$, and the images $p_{x,i,j}\in k$
of the $X_{x,i,j}$ are a common zero of all the polynomials. The matrices $P_x=(p_{x,i,j})$
satisfy $P_{x+y}=P_xP_y$ and $P_0=I$, so $\rho(x)=P_x$ is a homomorphism $A\to\GL_d(k)$, and
$\rd(f(x),\rho(x))\le Cr$ for every $x$ by \rfact7.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Let $k$ be algebraically closed, $A$ finitely generated and $f\colon A\to\GL_d(k)$ of defect at
most $r$. As $f(0)-f(0)^2=f(0)(I-f(0))$, $\rd(f(0),I)\le r$. Let $g=f$ off $0$ and $g(0)=I$. If
one input is zero, the new defect vanishes. If both inputs are nonzero and their sum is zero, only
the output changes and its rank change is at most $r$. All remaining defects are unchanged, so $g$
has defect at most $2r$.

Suppose first $\Tor A\ne0$ in $k$. In $A\cong\Z^\ell\times F$ the finite group $F$ embeds in the
torsion subgroup, so $\card F$ divides $\Tor A$ and is nonzero in $k$. For a finite $S\subseteq A$,
\cref{prop:finite-tests}, transported to $A$ and applied to $g$ with $H=2r$, gives a homomorphism
$\rho$ with $\rd(g(x),\rho(x))\le49538r$ for $x\in S$, hence $\rd(f(x),\rho(x))\le49538r$ for
$x\in S$, since $\rd(f(0),I)\le r$. The passage from finite sets above gives $\rho$ with
$\rd(f(x),\rho(x))\le49538r$ for every $x\in A$, which is the clause with $49538$.

For $148616$ choose a surjection $q\colon\Z^s\to A$. The map $f\circ q$ has defect at most $r$,
and the clause just proved, for $\Z^s$, whose torsion subgroup is trivial, gives a homomorphism
$\sigma$ with $\rd(f(q(u)),\sigma(u))\le49538r$ for all $u$. For $t\in\ker q$, as
$\rd(f(0),I)\le r$, $\rd(\sigma(t),I)\le49538r+r$. \Cref{prop:descent} with $N=\ker q$ and
$\beta=49539r$ gives a homomorphism $\rho'$ trivial on $\ker q$ with
$\rd(\rho'(u),\sigma(u))\le99078r$; it factors as $\rho'=\rho\circ q$, and
\[
\rd(f(q(u)),\rho(q(u)))\le49538r+99078r=148616r .
\]
Now let $A$ be countable and $\aleph_0<\#k$. Every $\langle s\rangle$ with $s$ finite is finitely
generated, so \cref{thm:countable} with $C=148616$ applies. If $\chr k=0$, the torsion subgroup of
$\langle s\rangle$ is finitely generated and torsion, hence finite, so
$\Tor{\langle s\rangle}\ne0$ in $k$, and \cref{thm:countable} applies with $C=49538$.
\end{proof}

The last statement of this section starts from a representation in another dimension.

\begin{lemma}\label{lem:conversion}
Let $k$ be a field, $A$ an abelian group, $m,N,r,a,b,c\in\N$, $\eta\colon A\to\GL_N(k)$ a
homomorphism, $T\colon A\to\GL_m(k)$ a map and $J\in k^{N\times m}$ with $\dim\ker J\le br$ and
$\rkn{\eta(g)J-JT(g)}\le cr$ for every $g\in A$.
\begin{enumerate}[label=(\alph*)]
\item If $k$ is algebraically closed and $N\le m+ar$, there is a homomorphism
$\rho\colon A\to\GL_m(k)$ with $\rd(T(g),\rho(g))\le(a+2b+c)r$ for every $g\in A$; for $a=b=136$
and $c=1090$ this is $1498r$.
\item If $A=\Z$ and $\rd(T(1),I)\le r$, then $\rd(T(j),I)\le(2c+b+1)r$ for every $j\in\Z$; for
$b=136$ and $c=1090$ this is $2317r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $W'=k^N\times k^{\pos{m-N}}$, $\eta'=\eta\times\mathrm{id}$ and $J'=(J,0)$, so
$m\le\dim W'\le m+ar$. The $\eta'(g)$ commute and span a finite-dimensional space of matrices. A
basis of this span consists of finitely many commuting matrices, so as in the proof of
\cref{lem:dimension} they have a common invariant subspace $E\subseteq W'$ of dimension $m$, and
$E$ is invariant under every $\eta'(g)$. Let $C$ be a complement of $\ker J$ in $k^m$ and $Q$ the
set of $v\in C$ with $J'v\in E$. Then $J'$ is injective on $Q$, and the codimension of $Q$ in $k^m$
is at most $(\dim W'-m)+\dim\ker J\le(a+b)r$. Extending bases extends $J'|_Q$ to an isomorphism
$e\colon k^m\to E$, and $\rho(g)=e^{-1}\eta'(g)e$ is a homomorphism. Fix $g$; the subspace
$Z=Q\cap\ker(\eta(g)J-JT(g))$ has codimension at most $(a+b+c)r$. For $v\in Z$ write $T(g)v=x+y$
with $x\in\ker J$ and $y\in C$. Then $J'y=J'T(g)v=\eta'(g)J'v\in E$, so $y\in Q$ and
$ey=\eta'(g)ev$, that is, $\rho(g)v=y$ and $(T(g)-\rho(g))v=x\in\ker J$. So $J(T(g)-\rho(g))$
vanishes on $Z$, and $\rd(T(g),\rho(g))\le\rkn{J(T(g)-\rho(g))}+\dim\ker J\le(a+2b+c)r$.

(b) Put $U=\eta(1)$. As $(U-I)J=(UJ-JT(1))+J(T(1)-I)$, this matrix has rank at most $(c+1)r$. If
$(U-I)Jv=0$, then $Jv$ is fixed by $U$, hence by every $U^j=\eta(j)$, so $\ker(U-I)J\subseteq
\ker(U^j-I)J$ and $\rkn{(U^j-I)J}\le(c+1)r$. Then $J(T(j)-I)=(U^j-I)J-(\eta(j)J-JT(j))$ has rank at
most $(2c+1)r$, and $\rd(T(j),I)\le(2c+1)r+\dim\ker J\le(2c+b+1)r$.
\end{proof}

\section{Fixed-dimension induction}\label{sec:transfer}


This section proves \cref{thm:C}. Let $f$ have defect at most $r$ and let $\sigma$ represent an
abelian subgroup $H$ of index $a$ within $Cr$ of $f$. For one coset $q$ with representative $s_q$ write $gs_q=s_{gq}c$ with $c\in H$; then
$f(s_{gq})\sigma(c)$ is compared with $f(g)f(s_q)$ through $f(s_{gq})f(c)$ and $f(gs_q)$, at cost
$(C+2)r$. Stacking the $a$ fibres embeds $k^d$ into a representation of dimension $ad$, and
\cref{lem:injective} cuts out one of dimension $d$, using only that invariant subspaces can be
enlarged by at most $a$ dimensions at a time.

\begin{lemma}\label{lem:injective}
Let $k$ be a field, $\Gamma$ a group, $V$ and $X$ finite-dimensional vector spaces over $k$,
$\pi\colon\Gamma\to\GL(V)$ a homomorphism and $a,R\in\N$. Call a subspace $L$ of $V$ invariant if
$\pi(g)L\subseteq L$ for every $g\in\Gamma$, and suppose that for all invariant $L_0,L$ with
$L_0\subsetneq L$ there is an invariant $M$ with $L_0\subsetneq M\subseteq L$ and
$\dim M\le\dim L_0+a$. Let $F\colon\Gamma\to\operatorname{End}(X)$ be a map and $J\colon X\to V$ an
injective linear map with $\rkn{\pi(g)J-JF(g)}\le R$ for every $g\in\Gamma$. Then there is a
homomorphism $\rho\colon\Gamma\to\GL(X)$ with $\rkn{\rho(g)-F(g)}\le9R+2a$ for every $g\in\Gamma$.
\end{lemma}

\begin{proof}
Let $n=\dim X$, $W=JX$ and $E_g=\pi(g)J-JF(g)$; then $\dim W=n$ and $\dim\ker E_g\ge n-R$. For
$x\in\ker E_g$ we have $\pi(g)Jx=JF(g)x\in W$, so the injective map $\pi(g)J$ sends $\ker E_g$ into
$W\cap\pi(g)W$, and $\dplus W{\pi(g)W}\le R$ for every $g$. By \cref{lem:global}, applied to the
subspace action $Y\mapsto\pi(g)Y$ (\cref{sec:graphs} with $c=1$), there is a subspace $L$
with $\pi(g)L=L$ for every $g$ and $\sdist WL\le2R$. Put $\ell=\dim L$ and $w=\dim(W\cap L)$, so that
$(n-w)+(\ell-w)\le2R$.

Choose an invariant subspace $L_0\subseteq L$ of greatest dimension at most $n$, and write
$\ell_0=\dim L_0$. If $\ell\le n$, then $L_0=L$. Otherwise maximality gives $\ell_0+a>n$: as
$L_0\subsetneq L$, the hypothesis gives an invariant $M$ with $L_0\subsetneq M\subseteq L$ and
$\dim M\le\ell_0+a$, and $\dim M>n$ by maximality. As
$(W\cap L)+L_0\subseteq L$ and $(W\cap L)\cap L_0=W\cap L_0$, the subspace $X_0=J^{-1}L_0$, of
dimension $\dim(W\cap L_0)$, satisfies $n-\dim X_0\le(n-w)+(\ell-\ell_0)$. This is at most
$n-w\le2R$ if $\ell\le n$, and at most $(n-w)+(\ell-n)+a\le2R+a$ otherwise, as $w\le n$.

Let $Y=L_0\times k^{n-\ell_0}$. Extending bases extends $x\mapsto(Jx,0)$ on $X_0$ to an isomorphism
$e\colon X\to Y$. As $\pi(g)L_0=L_0$, the maps $\rho(g)=e^{-1}(\pi(g)|_{L_0}\times\mathrm{id})e$ form a
homomorphism $\Gamma\to\GL(X)$. Let $\Psi\colon X\to V\times k^{n-\ell_0}$ be $e$ followed by the
inclusion, $\hat J=(J,0)$ and $P_g=\pi(g)\times\mathrm{id}$. Then $\Psi\rho(g)=P_g\Psi$, and
\[
\Psi\bigl(\rho(g)-F(g)\bigr)=P_g(\Psi-\hat J)-(\Psi-\hat J)F(g)+(E_g,0).
\]
Since $\Psi-\hat J$ vanishes on $X_0$ and $\Psi$ is injective,
$\rkn{\rho(g)-F(g)}\le2(2R+a)+R=5R+2a\le9R+2a$.
\end{proof}

\begin{theorem}\label{thm:induction}
Let $k$ be an algebraically closed field, $G$ a group and $H$ a subgroup of $G$ with $xy=yx$ for all
$x,y\in H$ and $\gindex GH\ne0$. Let $C,r,d\in\N$, let $f\colon G\to\GL_d(k)$ satisfy
$\rd(f(xy),f(x)f(y))\le r$ for all $x,y\in G$, and let $\sigma\colon H\to\GL_d(k)$ be a
homomorphism with $\rd(f(s),\sigma(s))\le Cr$ for every $s\in H$. Then there is a homomorphism
$\rho\colon G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le(9C+20)\gindex GH\,r$ for every $x\in G$.
\end{theorem}

\begin{proof}
Put $a=\gindex GH$. If $r=0$, then $f(xy)=f(x)f(y)$ for all $x,y$, and $\rho=f$ works. Let $r\ge1$.
The set $G/H$ of left cosets has $a$ elements. Choose $s_q\in q$ for $q\in G/H$ and put
$c(g,q)=s_{gq}^{-1}gs_q\in H$. Then $c(gh,q)=c(g,hq)\,c(h,q)$ and $c(1,q)=1$. On
$V=(k^d)^{G/H}$ put $(\pi(g)v)(q)=\sigma(c(g,g^{-1}q))\,v(g^{-1}q)$. The two identities give
$\pi(gh)=\pi(g)\pi(h)$ and $\pi(1)=1$, so $\pi$ is a representation of $G$ on $V$. Let
$J\colon k^d\to V$ be $(Jx)(q)=f(s_q)^{-1}x$; it is injective, each component being invertible.

Next fix $g$ and $q$ and put $t=s_{g^{-1}q}$, $t'=s_q$ and $s=c(g,g^{-1}q)$, so
that $t's=gt$. The $q$-component of $\pi(g)J-Jf(g)$ is $B_q=\sigma(s)f(t)^{-1}-f(t')^{-1}f(g)$, and
\[
f(t')B_qf(t)=f(t')\bigl(\sigma(s)-f(s)\bigr)+\bigl(f(t')f(s)-f(t's)\bigr)+\bigl(f(gt)-f(g)f(t)\bigr).
\]
The three terms have rank at most $Cr$, $r$ and $r$, and units do not change rank \rfact3, so
$\rkn{B_q}\le(C+2)r$. The rank of the stacked map is at most the sum of the ranks of its
components, hence
\[
\rkn{\pi(g)J-Jf(g)}\le a(C+2)r=:R\qquad(g\in G).
\]

Now let $L_0\subsetneq L$ be $\pi$-invariant. The maps $T_h$ induced by $\pi(h)$, $h\in H$, on
$V/L_0$ commute, as $H$ is abelian, and preserve the image $\bar L\ne0$ of $L$. Their span in
$\operatorname{End}(V/L_0)$ has a basis $T_{h_1},\dots,T_{h_n}$, and a common eigenvector
$w\in\bar L$ of these finitely many commuting maps, found as in the proof of
\cref{lem:dimension}, is an eigenvector of every linear combination, hence of every $T_h$. Write
$w=v+L_0$ with $v\in L\setminus L_0$, so $\pi(h)v-c_hv\in L_0$ with $c_h\in k$ for $h\in H$. Then
$M=L_0+\operatorname{span}\{\pi(g)v:g\in G\}$ is invariant and $L_0\subsetneq M\subseteq L$. For
$g\in G$ with $q=gH$ we have $h=s_q^{-1}g\in H$ and
\[
\pi(g)v=c_h\,\pi(s_q)v+\pi(s_q)\bigl(\pi(h)v-c_hv\bigr)\in k\,\pi(s_q)v+L_0 .
\]
Hence $M=L_0+\operatorname{span}\{\pi(s_q)v:q\in G/H\}$ and $\dim M\le\dim L_0+a$.

So \cref{lem:injective} applies to $\Gamma=G$, $X=k^d$, $F=f$, $J$, $a$ and $R$, and gives a
homomorphism $\rho\colon G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le9a(C+2)r+2a\le(9C+20)ar$, as
$a\le ar$.

This proves \cref{thm:C}~(1): if $\Pst kHC$, it applies to the restriction of $f$ to $H$ and
gives $\sigma$. For~(2) and~(3), a homomorphism on $H$ written additively is a homomorphism of
$H$, so $\Pad kHC$ implies $\Pst kHC$. In~(2), \cref{thm:B}~(1) gives $\Pad kH{148616}$, and
$\Pad kH{49538}$ if $\Tor H\ne0$ in $k$; here $\Tor H=\Tfo H$, and $\Tor H\ne0$ in $k$ if
$\chr k=0$, the torsion subgroup being finite. In~(3), \cref{thm:B}~(2) gives $\Pad kH{148616}$,
and $\Pad kH{49538}$ if $\chr k=0$. As $9\cdot148616+20=1337564$ and $9\cdot49538+20=445862$,
clause~(1) yields~(2) and~(3).
\end{proof}

\section{Irreducible separation and classification}\label{sec:converse}


This section proves the necessity half of \cref{thm:A} and completes its proof. Compressing a
representation $\pi\colon G\to\GL_{m+1}(k)$ to a coordinate hyperplane gives a matrix-valued map with
multiplicative defect at most one. Extending each compressed matrix from the kernel of its error to
a unit gives a map into $\GL_m(k)$ with defect at most two. A
homomorphism $\rho$ close to it would make the subspace $\{(Jx,x)\}$ of $k^{m+1}\oplus k^m$, given by the coordinate inclusion $J$,
almost invariant under $\pi\oplus\rho$, and \cref{lem:global} would give an invariant subspace close
to the graph. When $\pi$ is irreducible, every invariant subspace meets the graph trivially or
contains $k^{m+1}\oplus0$, and both are far from it. So stability bounds irreducible degrees
(\cref{prop:separation,cor:degrees}), which excludes $\Z$ over fields with irreducible polynomials of
unbounded degree (\cref{cor:Z-negative}); for finitely generated residually finite groups, finite
quotients and an explicit form of Jordan's theorem (\cref{lem:index}) then give one subgroup of
finite index on which all commutators vanish (\cref{prop:necessity}).

\begin{proposition}\label{prop:separation}
Let $k$ be a field, $G$ a group, $m\in\N$, $J\in k^{(m+1)\times m}$ the inclusion of the first $m$
coordinates and $\pi\colon G\to\GL_{m+1}(k)$ a homomorphism such that every subspace
$S\subseteq k^{m+1}$ with $\pi(g)S\subseteq S$ for all $g\in G$ is $0$ or $k^{m+1}$. Then there is a
map $f\colon G\to\GL_m(k)$ with $\rd(f(xy),f(x)f(y))\le2$ for all $x,y\in G$ and
$\rkn{\pi(g)J-Jf(g)}\le1$ for all $g\in G$ such that for every homomorphism
$\rho\colon G\to\GL_m(k)$ some $x\in G$ satisfies
\[
\frac m2-1\le\rd(f(x),\rho(x)),
\]
where the left side is a real number.
\end{proposition}

\begin{proof}
We first compress. Let $P$ project onto the first $m$ coordinates, so $PJ=I_m$; then $Q=I-JP$ has
rank at most $1$, since $QJ=0$ and $\rkn J=m$. For $g\in G$ put $c(g)=P\pi(g)J$, so that
\[
\pi(g)J=Jc(g)+Q\pi(g)J,\qquad c(gh)-c(g)c(h)=P\pi(g)Q\pi(h)J .
\]
The kernel $K(g)$ of $Q\pi(g)J$ has codimension at most $1$ in $k^m$, and $\pi(g)Jv=Jc(g)v$ for
$v\in K(g)$, so $c(g)$ is injective on $K(g)$. Extending bases gives $f(g)\in\GL_m(k)$ equal to
$c(g)$ on $K(g)$; then $\pi(g)J-Jf(g)$ vanishes on $K(g)$ and has rank at most $1$. For
$v\in K(y)\cap K(xy)$ we have $Q\pi(x)Jc(y)v=Q\pi(x)\pi(y)Jv=Q\pi(xy)Jv=0$, so $c(y)v\in K(x)$ and
$(f(xy)-f(x)f(y))v=(c(xy)-c(x)c(y))v=P\pi(x)Q\pi(y)Jv=0$. As $K(y)\cap K(xy)$ has codimension at
most $2$, $\rd(f(xy),f(x)f(y))\le2$.

Next we show that a near representation forces $m\le2s+2$. Let $\rho\colon G\to\GL_m(k)$ be a homomorphism
and $s\in\N$ with $\rd(f(g),\rho(g))\le s$ for all $g$. On $U=k^{m+1}\oplus k^m$ let
$\tau(g)=\pi(g)\oplus\rho(g)$; this is a homomorphism, so $Y\mapsto\tau(g)Y$ is a subspace action
(\cref{sec:graphs}, with $c=1$). Let $W=\{(Jx,x):x\in k^m\}$, of dimension $m$. Fix $g$, put
$A=\pi(g)J-Jf(g)$ and $B=\rho(g)-f(g)$. For $x\in\ker A\cap\ker B$,
\[
\tau(g)(Jx,x)=(\pi(g)Jx,\rho(g)x)=(Jf(g)x,f(g)x)\in W .
\]
Since $\rkn A\le1$ and $\rkn B\le s$, the subspace $\ker A\cap\ker B$ has dimension at least
$m-s-1$, so $\dplus W{\tau(g)W}\le s+1$. By \cref{lem:global}
there is $L\subseteq U$ with $\tau(g)L=L$ for every $g$ and
\[
\dim W+\dim L\le2\dim(W\cap L)+2(s+1) .
\]
Let $p_1,p_2$ be the two projections of $U$. As $p_1\tau(g)=\pi(g)p_1$, the subspace $p_1L$ is
invariant under $\pi$, hence $0$ or $k^{m+1}$. If $p_1L=0$, then $W\cap L=0$, since $p_1$ is
injective on $W$ ($J$ is injective), and the inequality for $L$ gives $m\le2s+2$. If
$p_1L=k^{m+1}$, then $\dim L\ge m+1$. The subspace $K=k^{m+1}\oplus0=\ker p_2$ is invariant under
every $\tau(g)$, so $p_1(L\cap K)$ is invariant under $\pi$. If it were $0$, then $L\cap K=0$ and
$\dim L+(m+1)\le\dim U=2m+1$, contradicting $\dim L\ge m+1$. Hence $p_1(L\cap K)=k^{m+1}$; an
element of $K$ is determined by its first component, so $K\subseteq L$. Now $(W\cap L)+K\subseteq L$
and $(W\cap L)\cap K=0$, as $p_2$ is injective on $W$, so $\dim(W\cap L)+m+1\le\dim L$. Inserting this
into the inequality for $L$ gives $m+1\le\dim(W\cap L)-m+2s+2\le2s+2$. In both cases $m\le2s+2$.

Finally, suppose that a homomorphism $\rho$ admits no point as claimed, so
$\rd(f(x),\rho(x))<m/2-1$ for every $x$. As both sides of $2\rd(f(x),\rho(x))+2<m$ are integers,
$2\rd(f(x),\rho(x))+3\le m$ for every $x$; at $x=1$ this shows $m\ge3$. With
$s=\fl{(m-3)/2}$ every $x$ satisfies $\rd(f(x),\rho(x))\le s$, and the previous step gives
$m\le2s+2\le m-1$, a contradiction.
\end{proof}

Applied to an irreducible representation, \cref{prop:separation} bounds its degree in terms of either
form of stability.

\begin{corollary}\label{cor:degrees}
Let $k$ be a field, $G$ a group, $D\in\N$ and $\pi\colon G\to\GL_D(k)$ a homomorphism such that every
subspace $S\subseteq k^D$ with $\pi(g)S\subseteq S$ for all $g\in G$ is $0$ or $k^D$.
\begin{enumerate}[label=(\alph*)]
\item Let $\delta>0$ be a real number such that for every $d\in\N$ with $d>0$ and every map
$f\colon G\to\GL_d(k)$ with $\rd(f(xy),f(x)f(y))\le\delta d$ for all $x,y\in G$ there is a
homomorphism $\rho\colon G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le d/8$ for every $x\in G$. Then
$D\le\cl{4/\delta}+8$.
\item Let $C\in\N$. If $\Pst kGC$ holds, then $D\le8C+5$.
\end{enumerate}
In particular, if for every $n\in\N$ the group $G$ has a homomorphism as above of some degree $D>n$, then
$\Nst kG$ fails and $\Pst kGC$ fails for every $C\in\N$.
\end{corollary}

\begin{proof}
For $D=0$ there is nothing to prove. Let $D=m+1$ and $f$ the map of \cref{prop:separation}. (a) If
$D>\cl{4/\delta}+8$, then $m>8$ and $2<\delta m$, so some $\rho$ is within $m/8$ of $f$ everywhere,
while $m/2-1\le\rd(f(x),\rho(x))$ at some $x$; thus $m\le8/3$, a contradiction. (b) $\Pst kGC$ at
$r=2$ gives $\rho$ with $m/2-1\le2C$, so $D=m+1\le8C+5$. The last assertion follows, as $\Nst kG$ at $\varepsilon=1/8$
yields a $\delta$ as in (a).
\end{proof}

\begin{corollary}\label{cor:Z-negative}
\begin{enumerate}[label=(\alph*)]
\item Let $k$ be a field such that for every $N\in\N$ some irreducible polynomial in $k[X]$ has
degree greater than $N$. Then $\Nst k\Z$ fails, and $\Pst k\Z C$ and $\Pad k\Z C$ fail for every
$C\in\N$.
\item The three conclusions of~(a) hold for $k=\Q$.
\item The three conclusions of~(a) hold for every finite field $k$.
\item Let $k$ be a field whose algebraic closure $\bar k$ has infinite dimension over $k$. Then for
every $N\in\N$ some irreducible polynomial in $k[X]$ has degree greater than $N$, and the three
conclusions of~(a) hold.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $K\supseteq k$ be a field with $\dim_kK=D$ finite and $\alpha\in K^\times$ with
$k[\alpha]=K$. In a $k$-basis of $K$, multiplication by $\alpha^n$ defines a homomorphism
$\pi\colon\Z\to\GL_D(k)$. A subspace of $k^D$ invariant under $\pi$ is a subspace $T$ of $K$
with $\alpha T\subseteq T$, hence $zT\subseteq T$ for every $z\in k[\alpha]=K$; if $T$ contains
$y\ne0$, then every $v=(vy^{-1})y$ lies in $T$, so $T$ is $0$ or $K$. If such $\pi$ exist in
unbounded degrees, the last assertion of \cref{cor:degrees} shows that $\Nst k\Z$ and every
$\Pst k\Z C$ fail, and $\Pad k\Z C$ fails as well, since it implies $\Pst k\Z C$: the two
conditions differ only in writing the group $\Z$ additively. For~(a), an irreducible $P$ of degree
at least $2$ gives $K=k[X]/(P)$ with $\alpha$ the class of $X$, which is nonzero. For~(b), the
cyclotomic polynomial $\Phi_p$ is irreducible over $\Q$ of degree $p-1$ for every prime $p$.
For~(c), let $K$ be the extension of $k$ of degree $n\ge1$ and $\alpha$ a generator of the cyclic
group $K^\times$; every nonzero element of $K$ is a power of $\alpha$, so $k[\alpha]=K$.

For~(d), suppose that every irreducible polynomial in $k[X]$ has degree at most $N$; then so has the
minimal polynomial over $k$ of every $x\in\bar k$. Let $q$ be the exponential characteristic of $k$
and $k_s$ the separable closure of $k$ in $\bar k$. The minimal polynomial of $x$ over $k_s$ is
$X^{q^n}-c$ for some $n$, and it divides that over $k$, so $q^n\le N$ and $x^{q^n}\in k_s$. As $\bar
k$ is algebraically closed, every $y\in\bar k$ is $x^{q^N}$ for some $x$, and $n\le N$ gives $y\in
k_s$; so $\bar k$ is separable over $k$. Choose $\alpha\in\bar k$ whose minimal polynomial has the
largest degree. For $\beta\in\bar k$, the primitive element theorem gives $k(\alpha,\beta)=k(\gamma)$, of
degree at most $\dim_kk(\alpha)$ over $k$, so $\beta\in k(\alpha)$. Hence $\bar k=k(\alpha)$ has finite
dimension, a contradiction, and~(a) applies.
\end{proof}

\subsection{Finite images and the necessity of virtual abelianness}\label{sec:converse-finite}

Finite quotients turn the degree bound of \cref{cor:degrees} into one subgroup of finite index. The
finite images are controlled by an explicit form of Jordan's theorem.

\begin{lemma}\label{lem:index}
\begin{enumerate}[label=(\alph*)]
\item For every $D\in\N$ every finite subgroup $V$ of $\GL_D(\C)$ has a normal subgroup $A$ with
$xy=yx$ for all $x,y\in A$ and $\gindex VA\le5^{2D^2}$.
\item Let $K$ be a field of characteristic zero, $G$ a group, $D\in\N$ and $\pi\colon G\to\GL_D(K)$
a homomorphism with finite image. Then there is a subgroup $B$ of $G$ with $\gindex GB\ne0$,
$\gindex GB\le9^{2D^2}$ and $\pi(x)\pi(y)=\pi(y)\pi(x)$ for all $x,y\in B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $D=0$ the group $V$ is trivial and $A=V$ has index one. Let $D\ge1$. Give $\C^D$ the norm
$\max_{g\in V}\lVert gv\rVert_\infty$, for which $V$ acts by isometries, and write $\lVert\cdot\rVert$
for the operator norm and $\kappa(a,b)=aba^{-1}b^{-1}$. The identity
$\kappa(a,b)-I=\bigl((a-I)(b-I)-(b-I)(a-I)\bigr)a^{-1}b^{-1}$ gives
$\lVert\kappa(a,b)-I\rVert\le2\lVert a-I\rVert\lVert b-I\rVert$, and the identity
$\kappa(a,b)-I=a(b-I)a^{-1}b^{-1}-(b-I)b^{-1}$ gives $\lVert\kappa(a,b)-I\rVert\le2\lVert b-I\rVert$. If every power of $c\in V$ lies at
distance less than $1$ from $I$, then $c=I$: the mean $P$ of $c^0,\dots,c^{\card V-1}$ is an
idempotent with $cP=P$ and $\lVert P-I\rVert<1$, so $P=I$. Hence, if $\lVert b-I\rVert<1/2$ and $a$
commutes with $\kappa(a,b)$, then $\kappa(a,b)=I$, since $\kappa(a,b)^j=\kappa(a^j,b)$ lies within
$2\lVert b-I\rVert<1$ of $I$. For $a,b$ in the set $S=\{g\in V:\lVert g-I\rVert<1/2\}$ the
elements $b_0=b$, $b_{i+1}=\kappa(a,b_i)$ satisfy $\lVert b_{i+1}-I\rVert\le q\lVert b_i-I\rVert$
with $q=2\lVert a-I\rVert<1$, so
they are eventually $I$, as $V$ is finite; descending with the previous step gives $ab=ba$. The set
$S$ is closed under conjugation, so it generates a normal abelian subgroup $A$. If $g,h\in V$ lie
in distinct cosets of $A$, then $\lVert g-h\rVert=\lVert h^{-1}g-I\rVert\ge1/2$. So the open balls
of radius $1/4$ about coset representatives are disjoint, and they lie in the open ball of radius
$5/4$ about zero of the operator space, of real dimension $2D^2$; comparing volumes gives
$\gindex VA\le5^{2D^2}$.

(b) The entries of the finitely many $\pi(g)$ generate a countable subfield, which embeds into $\C$
by sending a transcendence basis over $\Q$ into the uncountable one of $\C$ and extending over the
algebraic part. The resulting homomorphism $\psi\colon G\to\GL_D(\C)$ has the same fibres as $\pi$;
let $B$ be the preimage of the subgroup $A$ of (a) for $V=\psi(G)$, of index at most
$5^{2D^2}\le9^{2D^2}$.
\end{proof}

M\"uller proves the bound $25^{D^2}$ for the index of an abelian normal subgroup of a finite
subgroup of $\GL_D(\C)$ by an invariant norm, commuting of the elements near the identity and a
ball-packing count \cite[\S\S2--4]{MullerJordan}.

Akhtiamov and Dogon prove that a finitely generated residually finite group that is not virtually
abelian has irreducible finite-dimensional unitary representations of arbitrarily large dimension
\cite[Lemma~2.4(2), pp.~5--6]{AkhtiamovDogon}; their proof passes through finite images, Jordan's
theorem and an intersection of subgroups of bounded index.

\begin{proposition}\label{prop:necessity}
Let $k$ be a field of characteristic zero and $G$ a finitely generated residually finite group. If
$\Nst kG$ holds, then $G$ has a subgroup $H$ with $\gindex GH\ne0$ and $xy=yx$ for all $x,y\in H$.
\end{proposition}

\begin{proof}
Suppose that no such $H$ exists. Let $\delta>0$ be given by $\Nst kG$ for $\varepsilon=1/8$, and put
$D_0=\cl{4/\delta}+8$. For a subgroup $N$ of finite index let $\tau_N$ be the representation of $G$
on $k^{G/N}$ by $(\tau_N(g)v)(q)=v(g^{-1}q)$; its image is finite. Call an invariant subspace $U$
irreducible if its only invariant subspaces are $0$ and $U$. Coordinates in a basis of $U$ give a
homomorphism $\pi\colon G\to\GL_{\dim U}(k)$ with finite image whose only invariant subspaces are
$0$ and $k^{\dim U}$, and such that $\pi(g)=I$ implies that $\tau_N(g)$ is the identity on $U$. By
\cref{cor:degrees}(a), $\dim U\le D_0$.

As $G$ is finitely generated, it has finitely many subgroups of each index $i\ge1$: such a subgroup
is the stabiliser of a point in an action of $G$ on $\{1,\dots,i\}$, which is determined by the
permutations assigned to a finite generating set. Hence the intersection $\Delta$ of all subgroups
$B$ with $0\ne\gindex GB\le9^{2D_0^2}$ has finite index. Let $x,y\in\Delta$, $c=xy(yx)^{-1}$ and $N$
of finite index. On every irreducible $U$, \cref{lem:index}(b) applied to $\pi$ gives a subgroup $B$
with $0\ne\gindex GB\le9^{2(\dim U)^2}\le9^{2D_0^2}$, hence $\Delta\subseteq B$, and
$\pi(x)\pi(y)=\pi(y)\pi(x)$, so $\pi(c)=I$ and $\tau_N(c)$ is the
identity on $U$. Every invariant $S\ne0$ contains an irreducible subspace, and averaging a
projection over the finite image of $\tau_N$ ($k$ has characteristic zero) gives it an invariant
complement in $S$, as in \cref{lem:commuting}; by induction on dimension $\tau_N(c)$ is the
identity. Evaluating $\tau_N(c)v$ for the indicator $v$ of the coset $N$ at $cN$ gives $cN=N$. So
$c$ lies in every subgroup of finite index, $c=1$ by residual finiteness, and $\Delta$ is an abelian
subgroup of finite index, a contradiction.
\end{proof}

\subsection{The proof of \texorpdfstring{\cref{thm:A}}{Theorem A}}\label{sec:converse-proof}

\begin{proof}[Proof of \cref{thm:A}]
First, $\Pst kGC$ implies $\Nst kG$ for every field $k$, group $G$ and $C\in\N$. If $C\ge1$, then
for every real $\varepsilon>0$, every $d\in\N$ and every map $f\colon G\to\GL_d(k)$ with
$\rd(f(xy),f(x)f(y))\le\varepsilon d/C$ for all $x,y\in G$ there is a homomorphism
$\rho\colon G\to\GL_d(k)$ with $\rd(f(x),\rho(x))\le\varepsilon d$ for every $x\in G$: as ranks are
integers, $f$ has defect at most $r=\fl{\varepsilon d/C}$, and $\Pst kGC$ gives $\rho$ within
$Cr\le\varepsilon d$. If $C=0$, the same holds with every real $\delta>0$ in place of
$\varepsilon/C$: every map has defect at most $d$, and $\Pst kG0$ gives $\rho=f$.

Let $H$ be a subgroup with $a=\gindex GH\ne0$ and $xy=yx$ for all $x,y\in H$. By Schreier's lemma
$H$ is finitely generated; written additively, its torsion subgroup is finite, of order nonzero in
$k$ as $\chr k=0$. Let $f\colon G\to\GL_d(k)$ have defect at most $r$. By \cref{thm:B} the
restriction of $f$ to $H$ is within $49538r$ of a homomorphism $\sigma\colon H\to\GL_d(k)$, and
\cref{thm:induction} with $C=49538$ gives a homomorphism $\rho\colon G\to\GL_d(k)$ with
$\rd(f(x),\rho(x))\le(9\cdot49538+20)ar=445862ar$ for every $x\in G$. So $\Pst kG{445862a}$ holds,
and $\Nst kG$ follows by the first step. Conversely, $\Nst kG$ gives such a subgroup $H$ by
\cref{prop:necessity}, and $\Pst kGC$ gives $\Nst kG$ by the first step. These are the two
equivalences of \cref{thm:A}.
\end{proof}

For finitely generated residually finite groups, necessity holds over every field of characteristic
zero: if $\Nst kG$ holds, or $\Pst kGC$ holds for some $C\in\N$, then $G$ has a subgroup $H$ with
$\gindex GH\ne0$ and $xy=yx$ for all $x,y\in H$, by \cref{prop:necessity} and the first step of the
proof of \cref{thm:A}.

\section{Finite-triangle tests and powers}\label{sec:powers}


This section is independent of the abelian and virtually abelian arguments; it uses only
\cref{sec:defs}. Its subject is the following theorem, in which $k$ is an arbitrary field. The
first two assertions use a finite triangle of tests. The third is a consequence for a map defined on
the whole group $\Z$.

\begingroup\lettered{D}
\begin{theorem}\label{thm:D}
The following hold.
\begin{enumerate}[label=(\arabic*)]
\item For every field $k$, all $n,d,h\in\N$ and every map $f\colon\N\to\GL_d(k)$, if
$\rd(f(a+b),f(a)f(b))\le h$ for all $a,b\in\N$ with $a+b\le n$, and $\rd(f(1),I)\le h$, then
$\rd(f(n),I)\le7510h$.
\item For every field $k$, all $n,d,h\in\N$ and all $U,V\in\GL_d(k)$, if $\rd(U,V)\le h$, and
$\rd(U^aV^b,V^bU^a)\le h$ for all $a,b\in\N$ with $a+b\le n$, then $\rd(U^n,V^n)\le7510h$.
\item For every field $k$, all $d,h\in\N$ and every map $f\colon\Z\to\GL_d(k)$, if
$\rd(f(a+b),f(a)f(b))\le h$ for all $a,b\in\Z$, and $\rd(f(1),I)\le h$, then $\rd(f(j),I)\le7512h$
for every $j\in\Z$.
\end{enumerate}
\end{theorem}
\endgroup

For additive tests, every map $f$ from $\Z$ to the linear maps between two vector spaces over a field
such that $f(a+b)-f(a)-f(b)$ has rank at most $r$ for all $a,b\in\Z$ satisfies: $f(j)-jf(1)$ has
rank at most $76r$ for every $j\in\Z$ \cite[batch \texttt{B0074}, \texttt{R0160},
\texttt{B0074/Statements/Main.lean}, lines 78--86]{clarelab2026math}.

The following examples are computed directly. Over $\Q$, the map $f(j)=\mathrm{diag}(2^{1-j},2^j)$
on $\Z$ satisfies $\rd(f(a+b),f(a)f(b))\le1$ for all $a,b\in\Z$, $\rd(f(1),I)=1$ and
$\rd(f(2),I)=2$.
Let $e_0,\dots,e_3$ be the standard basis of $\Q^4$, $U$ the permutation matrix with
$Ue_i=e_{i+1}$, indices modulo $4$, and $V=U\,\mathrm{diag}(2,2,1,1)$; then $\rd(U,V)=2$,
$\rd(UV,VU)=2$ and $\rd(U^2,V^2)=3$.
For every field $k$ and every $m\ge1$, let $e_0,\dots,e_{2m-1}$ be the standard basis of $k^{2m}$,
$S$ the permutation matrix with $Se_{i+1}=e_i$, indices modulo $2m$, $P$ the permutation matrix
that exchanges $e_0$ and $e_m$ and fixes the other $e_i$, and $V=SP$; then $\rd(S,V)=1$,
$\rd(SV,VS)\le2$ and $\rd(S^m,V^m)=m$.

For matrices $X,Y,Z$ of one size the identity $Z-I=(Z-XY)+(X-I)Y+(Y-I)$ gives
$\rd(Z,I)\le\rd(Z,XY)+\rd(X,I)+\rd(Y,I)$. With $X=f(1)$, $Y=f(j)$ and $Z=f(j+1)$, after replacing $f(0)$ by
$I$, as justified below, the tests give $\rd(f(j),I)\le2jh$ for $0\le j\le n$. This bound grows with the length of
the interval, and it is used below only for $n\le16$. For longer intervals the values
$f(0),\dots,f(m-1)$ are placed on $m$ fibres arranged in a cycle, and a perturbed cyclic shift $B$
is compared with the exact cyclic shift $A$. A power $B^b$ moves the fibre at $x$ to the fibre at
$x+b$; when $x+b>m$ the step crosses the end of the interval, and with $c=x+b-m$ its coefficient is
$f(c)f(m)f(x)^{-1}$. The identity
\[
f(c)f(m)-f(b)f(x)=f(c)\bigl(f(m)-f(m-x)f(x)\bigr)+\bigl(f(c)f(m-x)-f(b)\bigr)f(x)
\]
compares it with $f(b)$ through the two tests at $(m-x,x)$ and $(c,m-x)$, both inside the triangle
since $c+(m-x)=b$. Thus $B^l$ is close to the shift that applies $f(l)$ on each of the $m$
fibres, and a bound $\rd(B^l,A^l)\le Cmh$ gives $\rd(f(l),I)\le(C+2)h$ after division by $m$. Such a bound is obtained from a
polynomial in $B$ that almost commutes with $A$ (an interval estimate in the proof of \cref{prop:good-period}); the local estimate
\cref{lem:local} enters with width $1/m$, and this factor $1/m$ is exactly what the $m$ steps of
the polynomial consume. Derivatives in the coefficients of the polynomial and the eigenprojections
of $A$ then turn this into a comparison of powers (\cref{lem:powers}).

For a field $k$ we write $k(t)$ for the field of fractions of the polynomial ring
$k[t_0,t_1,\dots]$ in countably many variables, and we regard matrices over $k$ as matrices over
$k(t)$; ranks do not change \rfact6. For $m>0$, $b\in\Z/m$ and a family
$g=(g_z)_{z\in\Z/m}$ of $d\times d$ matrices, $\Sh bg$ is the matrix with rows and columns indexed by
$\nset d\times\Z/m$ whose entry at $((i,y),(j,z))$ is $(g_z)_{ij}$ if $y=z+b$ and $0$ otherwise; it
sends the fibre at $z$ to the fibre at $z+b$ by $g_z$. A matrix in place of $g$ means the constant
family, and $S_b=\Sh bI$. We write $\bar z\in\nset m$ for the representative of $z\in\Z/m$. The
rules for shifts are
\[
\Sh bg\,\Sh c{g'}=\Sh{b+c}{z\mapsto g_{z+c}\,g'_z},\qquad
\rkn{\Sh bg}\le\sum_{z\in\Z/m}\rkn{g_z},\qquad m\rkn X\le\rkn{\Sh bX}.
\]
The first is a computation of entries. For the second, $\Sh bg$ is the sum over $z$ of the matrices
that keep only the column fibre at $z$, and each of them factors through $g_z$. For the third,
$\Sh bX=S_b\,\Sh0X$ with $S_b$ invertible, and if $EXE'=I$ has size $\rkn X$ \rfact5, the block
diagonal matrices with $m$ diagonal blocks $E$ and with $m$ diagonal blocks $E'$ multiply $\Sh0X$ to
the identity of size $m\rkn X$, so $m\rkn X\le\rkn{\Sh0X}$ by \rfact5.

The comparison of powers rests on the following lemma.

\begin{lemma}\label{lem:powers}
Let $k$ be a field, $\iota$ a finite set and $m\in\N$ with $m\ne0$ in $k$, let $\zeta\in k$ be a
primitive $m$-th root of unity, and let $A,B\in k^{\iota\times\iota}$ with $A^m=I$. If
$X\in k(t)^{\iota\times\iota}$ and $s\in\N$ satisfy $XA=AX$ and
$\rkn{X-\sum_{i=0}^mt_iB^i}\le s$, then $\rkn{B^l-A^l}\le7s+\rkn{B-A}$ for every $l\in\N$ with
$l\le m$.
\end{lemma}

\begin{proof}
Let $K=k(t)$, $p=\sum_{i=0}^mt_iB^i$ and $r=\rkn{X-p}\le s$, and factor $X-p=JT$ with
$J\in K^{\iota\times\nset r}$ and $T\in K^{\nset r\times\iota}$ \rfact5. For $j\in\N$ let $\partial_j$
be the derivation of $K$ in $t_j$ from the proof of \cref{lem:differentiation}, applied to matrices
entry by entry. The quotient-rule derivation on the rational function field exists over every base
field; the infinitude assumption of \cref{lem:differentiation} was needed only for specialisation.
The derivation $\partial_j$ kills $k$, and $\partial_jt_i$ is $1$ for $i=j$ and $0$ otherwise. Put
$Y_j=\partial_jX$. Differentiating $XA=AX$ gives $Y_jA=AY_j$. For $j\le m$ we have
$\partial_jp=B^j$, and differentiating $X-p=JT$ gives
\[
Y_j-B^j=(\partial_jJ)T+J\,\partial_jT\qquad(j\le m),
\]
so $\rkn{Y_j-B^j}\le2r$. Put $Z_j=Y_{j+1}-AY_j$. Then $Z_jA=AZ_j$, and induction on $l$ gives
$Y_l-A^lY_0=\sum_{j<l}A^{l-1-j}Z_j$. For $j<m$ the displayed identity at $j+1$ and at $j$, together
with $B^{j+1}-AB^j=(B-A)B^j$, gives
\[
Z_j=(B-A)B^j+(\partial_{j+1}J-A\,\partial_jJ)T+J\,\partial_{j+1}T-(AJ)\,\partial_jT .
\]
Let $t'_0,t'_1,\dots$ be a second sequence of variables and $N=\sum_{j<m}t'_jZ_j$ over $K(t')$.
Summing the last identity,
\[
N=(B-A)\sum_{j<m}t'_jB^j+\Bigl(\sum_{j<m}t'_j(\partial_{j+1}J-A\,\partial_jJ)\Bigr)T
+J\sum_{j<m}t'_j\,\partial_{j+1}T-(AJ)\sum_{j<m}t'_j\,\partial_jT .
\]
The first term has rank at most $\rkn{B-A}$ by \rfact2 and \rfact6, and each of the remaining three terms factors
through $K(t')^r$, so $\rkn N\le e$ with $e=\rkn{B-A}+3r$.

The spectral substitution now bounds $M=\sum_{j<l}A^{l-1-j}Z_j$ by $e$ for $l\le m$, using only that
the $Z_j$ commute with $A$. Since $m\ne0$ in $K$ and $\zeta$ is a primitive $m$-th root of unity in
$K$, we may put, for $i<m$, $\mu_i=\zeta^i$ and
\[
P_i=\frac1m\sum_{a<m}\mu_i^{-a}A^a .
\]
Shifting the index of summation and using $A^m=I=\mu_i^m$ gives $AP_i=\mu_iP_i$, hence
$A^nP_i=\mu_i^nP_i$ for $n\in\N$. For $0<a<m$ the element $\zeta^{-a}\ne1$ satisfies
$(\zeta^{-a})^m=1$, so $\sum_{i<m}\zeta^{-ai}=0$; exchanging the sums gives $\sum_{i<m}P_i=I$. In the
same way $P_iP_j=\frac1m\sum_{a<m}(\mu_i/\mu_j)^aP_i$ equals $P_i$ for $i=j$ and $0$ for $i\ne j$.
Every $Z_j$ commutes with $A$, hence with every $P_i$, and so does $N$. Fix $i<m$. Then
\[
MP_i=\sum_{j<l}A^{l-1-j}Z_jP_i=\sum_{j<l}\mu_i^{l-1-j}Z_jP_i .
\]
The matrix $NP_i=\sum_{j<m}t'_jZ_jP_i$ has entries in the polynomial ring $R=K[t'_0,t'_1,\dots]$. Let
$\mathrm{ev}\colon R\to K$ be the evaluation at $t'_j=\mu_i^{l-1-j}$ for $j<l$ and $t'_j=0$ for all
$j\ge l$; it is the identity on $K$, and it maps $NP_i$ to $MP_i$. The second part of \rfact6, with
the inclusion of $R$ into $K(t')$, gives $\rkn{MP_i}\le\rkn{NP_i}$. The point of evaluation depends on
$i$, but each summand is bounded by its own generic rank, and the next step uses only the generic
matrix $N$. Since $M=\sum_iMP_i$, we get $\rkn M\le\sum_i\rkn{NP_i}$ \rfact1. If
$E_iNP_iE'_i=I$ has size $\rkn{NP_i}$ \rfact5, then $(E_iP_i)N(P_jE'_j)=E_iNP_iP_jE'_j$ is this
identity for $i=j$ and $0$ for $i\ne j$; the matrices stacked from the $E_iP_i$ and from the
$P_jE'_j$ multiply $N$ to the identity of size $\sum_i\rkn{NP_i}$, and \rfact5 gives
$\sum_i\rkn{NP_i}\le\rkn N\le e$. Thus $\rkn{Y_l-A^lY_0}=\rkn M\le e$.

Finally $B^l-A^l=-(Y_l-B^l)+(Y_l-A^lY_0)+A^l(Y_0-I)$, and $B^0=I$, so
$\rkn{B^l-A^l}\le2r+e+2r=7r+\rkn{B-A}\le7s+\rkn{B-A}$, the ranks being the same over $k$ and
over $K$ \rfact6.
\end{proof}

\begin{proposition}\label{prop:good-period}
Let $k$ be a field, let $m,d,h\in\N$ with $m\ge16$ and $m\ne0$ in $k$, and let $f\colon\N\to\GL_d(k)$
satisfy $f(0)=I$, $\rd(f(a+b),f(a)f(b))\le h$ for all $a,b\in\N$ with $a+b\le m$, and
$\rd(f(1),I)\le h$. Then $\rd(f(l),I)\le7508h$ for every $l\in\N$ with $l\le m$.
\end{proposition}

\begin{proof}
Let $\bar k$ be an algebraic closure of $k$. Since $m\ne0$ in $\bar k$, the field $\bar k$ contains a
primitive $m$-th root of unity. The map $j\mapsto f(j)$, read in $\GL_d(\bar k)$, satisfies the
hypotheses over $\bar k$, and the ranks in the hypotheses and in the conclusion are the same over $k$
and over $\bar k$ \rfact6. So we may assume that $k$ contains a primitive $m$-th root of unity
$\zeta$.

For $n\in\N$ put $F(n)=f(n\bmod m)\,f(m)^{\fl{n/m}}$. Then $F(n+m)=F(n)f(m)$, and $F(n)=f(n)$ for
$n\le m$ because $f(0)=I$. By induction on $\fl{n/m}$ the ratio $F(n+1)F(n)^{-1}$ depends only on
$n\bmod m$. For $b\in\N$ and $z\in\Z/m$ put $\gamma_b(z)=F(\bar z+b)F(\bar z)^{-1}$, and let $A=S_1$
and $B=\Sh1{\gamma_1}$. By the rules for shifts $B$ is invertible with inverse
$\Sh{-1}{z\mapsto \gamma_1(z-1)^{-1}}$, $A^a=S_a$ for $a\in\N$, so $A^m=I$, and $B^b=\Sh b{\gamma_b}$
for $b\in\N$: the induction step is $\gamma_1(z+b)\,\gamma_b(z)=\gamma_{b+1}(z)$, which is the
periodicity of the ratios.

Let $b\le m$ and $x<m$. Then $\rd(F(x+b),f(b)F(x))\le2h$. If $x+b\le m$, this is the test at
$(b,x)$. If $x+b>m$, then $c=x+b-m<m$, $F(x+b)=f(c)f(m)$ and $F(x)=f(x)$, and the identity at the
opening of this section bounds the rank by the tests at $(m-x,x)$ and $(c,m-x)$, with \rfact1
and~\rfact3. Taking $x=\bar z$ and multiplying on the right by $F(x)^{-1}$ gives
$\rd(\gamma_b(z),f(b))\le2h$ for every $z$, and since $B^b-\Sh b{f(b)}=\Sh b{\gamma_b-f(b)}$, the
second rule for shifts gives
\[
\rd\bigl(B^b,\Sh b{f(b)}\bigr)\le2mh\qquad(b\le m).
\]
For $x=\bar z$ we have $\gamma_1(z)-I=\bigl((f(1+x)-f(1)f(x))+(f(1)-I)f(x)\bigr)f(x)^{-1}$, since
$x+1\le m$; the test at $(1,x)$ and the test at one give $\rd(\gamma_1(z),I)\le2h$, hence
$\rd(B,A)\le2mh$. Finally $S_a$ commutes with $\Sh b{f(b)}$ by the first rule for shifts, so
$\comm{A^a}{B^b}=\comm{A^a}{B^b-\Sh b{f(b)}}$, and the last bound gives
\[
\rkn{\comm{A^a}{B^b}}\le4mh\qquad(a\in\N,\ b\le m).
\]

These bounds for $b<m$ give a bound for a polynomial of degree $m$ in $B$ through the following
interval estimate: for every field $K$, finite set $\iota$, $X\in K^{\iota\times\iota}$, invertible
$T\in K^{\iota\times\iota}$ and $m,h_0\in\N$ with $m\ge16$, if $\rkn{\comm X{T^j}}\le h_0$ for every
$j\in\N$ with $j<m$, then for every $u\colon\N\to K$ the matrix $p=\sum_{j=0}^mu_jT^j$ satisfies
$\rkn{\comm Xp}\le134h_0$.
To prove it, let $V=K^\iota$ and $W=\graph X\subseteq V\oplus V$, so $\dim W=\card\iota$. The maps
$T^j\oplus T^j$, $j\in\Z$, define a subspace action of $\Z$ on $V\oplus V$ (\cref{sec:graphs});
write $T^jY$ for the image of $Y$. By \cref{lem:graph}~(a), $\dplus W{T^jW}\le\rkn{\comm{T^j}X}\le
h_0$ for $j$ in $Q=\{0,\dots,m-1\}$. Let $P=\{1\}$. Since $(1+Q)\setminus Q\subseteq\{m\}$, the set
hypothesis of \cref{lem:local} holds with $\delta=1/m\le1/16$, and \cref{lem:local} gives
$L_-\subseteq L\subseteq L_+$ with $L_-\subseteq TL\subseteq L_+$, $3\sdist WL\le16h_0$ and
$\dim L_+-\dim L_-\le256h_0/m$. As $L+TL\subseteq L_+$, $L_-\subseteq L\cap TL$ and
$\dim(L+TL)+\dim(L\cap TL)=2\dim L$, we get $2\,\dplus L{TL}\le256h_0/m$, that is $m\,\dplus L{TL}\le128h_0$. Put $L_0=L$ and
$L_{J+1}=L+TL_J$. Since $L\subseteq L_J$, we have $L\cap TL\subseteq L\cap TL_J$, and modularity of
dimension gives $\dim L_{J+1}\le\dim L+\dim L_J-\dim(L\cap TL)=\dim L_J+\dplus L{TL}$. Hence $\dim L_m\le\dim L+128h_0$. By
induction on $J$, $T^jL\subseteq L_J$ for $j\le J$, so $L\subseteq L_m$ and $(p\oplus p)L\subseteq
L_m$; the term of degree $m$, which was not tested, is reached by the last step of this iteration.
Then \cref{lem:graph}~(b), with $Y=p$ and $L'=L_m$, gives
$\rkn{\comm Xp}=\rkn{\comm pX}\le\sdist WL+\dim L_m-\dim L\le\tfrac{16}3h_0+128h_0\le134h_0$.

Apply the interval estimate over $K=k(t)$ with $A^a$, $B$, $4mh$ and $(t_j)_j$ in place of $X$, $T$,
$h_0$ and $u$; with $p=\sum_{j=0}^mt_jB^j$ it gives $\rkn{\comm{A^a}p}\le536mh$ for every $a\in\N$.
Since $A^m=I$, the map $z\mapsto A^{\bar z}$ is a homomorphism from $\Z/m$ to the invertible matrices
over $K$, and the order $m$ of $\Z/m$ is nonzero in $K$. By \cref{lem:commuting} there is a matrix
$X$ over $K$ with $XA=AX$ and $\rd(X,p)\le s$, where $s=2\cdot536mh=1072mh$.

Let $l\le m$. \Cref{lem:powers}, applied to $A$, $B$ and $X$, gives
$\rd(B^l,A^l)\le7s+\rd(B,A)\le7504mh+2mh$. Since $\Sh l{f(l)}-A^l=\Sh l{f(l)-I}$, the third rule for
shifts, \rfact1 and the bound $\rd(B^l,\Sh l{f(l)})\le2mh$ give
\[
m\,\rd(f(l),I)\le\rd\bigl(\Sh l{f(l)},B^l\bigr)+\rd(B^l,A^l)\le2mh+7504mh+2mh=7508mh ,
\]
and division by $m>0$ completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}]
(1) The test at $(0,0)$ gives $\rkn{f(0)(I-f(0))}\le h$, so $\rd(f(0),I)\le h$ by \rfact3; this
settles $n=0$. For $n>0$ the map $g$ with $g(0)=I$ and $g(j)=f(j)$ for $j>0$ passes the same tests,
its defect at $(a,b)$ being zero if $a=0$ or $b=0$, and $g(n)=f(n)$. For $n\le16$ the iteration at
the opening of this section gives $\rd(g(n),I)\le2nh$. For $n\ge17$ apply \cref{prop:good-period}
to $g$ with $m=l=n$ if $n\ne0$ in $k$; otherwise $n-1\ne0$ in $k$, apply it with $m=l=n-1$, and add
the tests at $(1,n-1)$ and at one: $7508h+2h=7510h$.
(2) The map $f(j)=U^{-j}V^j$ satisfies
$f(a+b)-f(a)f(b)=U^{-a}U^{-b}(V^aU^b-U^bV^a)U^{-b}V^b$, so its tests are those of (2) at the
reversed pair $(b,a)$; moreover $f(1)-I=U^{-1}(V-U)$ and $f(n)-I=U^{-n}(V^n-U^n)$, and (1) applies.
(3) For $N\in\N$, (1) gives $\rd(f(N),I)\le7510h$, and
$f(-N)-I=f(N)^{-1}\bigl((f(N)f(-N)-f(0))+(f(0)-I)\bigr)+(f(N)^{-1}-I)$ adds the tests at
$(N,-N)$ and $(0,0)$, since $\rd(f(N)^{-1},I)=\rd(f(N),I)$: in all $7512h$.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batches B0163 and B0074 at commit d54d06dd},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{AkhtiamovDogon,
  author = {Akhtiamov, Danil and Dogon, Alon},
  title = {On Uniform {Hilbert Schmidt} Stability of Groups},
  date = {2021-09-25}, version = {2},
  eprinttype = {arxiv}, eprint = {2010.10304v2}, eprintclass = {math.GR},
  url = {https://arxiv.org/abs/2010.10304v2}
}

@online{BachnerUniform,
  author = {Bachner, Benjamin},
  title = {Uniform Rank-Metric Stability of {Lie} Algebras and Groups},
  date = {2026-04-15}, version = {2},
  eprinttype = {arxiv}, eprint = {2408.15614v2}, eprintclass = {math.GR},
  url = {https://arxiv.org/abs/2408.15614v2}
}

@online{MallahiKaraiYekta,
  author = {Mallahi-Karai, Keivan and Mohammadi Yekta, Maryam},
  title = {Optimal Linear Sofic Approximations of Countable Groups},
  date = {2024-12-03}, version = {3},
  eprinttype = {arxiv}, eprint = {2112.10111v3}, eprintclass = {math.GR},
  url = {https://arxiv.org/abs/2112.10111v3}
}

@online{MasehFinite,
  author = {{maseh87}}, title = {Adversarial Check of sign-stability.md},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {62b2a02e5b25beb17c555468f68fdd301ea20348},
  url = {https://github.com/SauersML/group-approximation/blob/62b2a02e5b25beb17c555468f68fdd301ea20348/research/artifacts/two-tapes-branches/sign-attack.md}
}

@online{SauersTransfer,
  author = {{SauersML}}, title = {Referee Check: Nonabelian Differentiation and Extensions},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {99e0c940ac3d46ec96d9d26d7a15a2791ec39435},
  url = {https://github.com/SauersML/group-approximation/blob/99e0c940ac3d46ec96d9d26d7a15a2791ec39435/research/artifacts/two-tapes-branches/derived-audit.md}
}

@online{SauersCountable,
  author = {{SauersML}},
  title = {Unrestricted Twisted Abelian Repair via Local Pencils and {Hankel} Ranks},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {653792f49afb00d9add2cf6452e2117daf73e834},
  url = {https://github.com/SauersML/group-approximation/blob/653792f49afb00d9add2cf6452e2117daf73e834/research/artifacts/two-tapes-branches/check-infinite.md}
}

@online{PolishchukRyan,
  author = {Polishchuk, Alexander and Ryan, Jack},
  title = {Almost Invariant Elements in Modular Lattices and Subspaces},
  date = {2026-12-01}, version = {1},
  eprinttype = {arxiv}, eprint = {2612.00906v1}, eprintclass = {math.RT},
  url = {https://arxiv.org/abs/2612.00906v1}
}

@software{RyanAllGroups,
  author = {Ryan, Jack},
  title = {Almost Invariant Subspaces Are Close to Invariant Subspaces, in {Lean} 4},
  date = {2026-12-12}, version = {0c127b8328bbb5cf8d46bcf3610044418b0bdf51},
  url = {https://github.com/jackryan225/almost-invariant-subspaces/blob/0c127b8328bbb5cf8d46bcf3610044418b0bdf51/AlmostInvariant/AllGroups.lean}
}

@online{KazhdanPolishchuk,
  author = {Kazhdan, David and Polishchuk, Alexander},
  title = {Almost Invariant Subspaces and Operators},
  date = {2021-07-16}, version = {1},
  eprinttype = {arxiv}, eprint = {2107.08085v1}, eprintclass = {math.RT},
  url = {https://arxiv.org/abs/2107.08085v1}
}

@online{MasehSign,
  author = {{maseh87}}, title = {Uniform Linear Rank Stability of Finite Abelian Groups in Characteristic Zero},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {62b2a02e5b25beb17c555468f68fdd301ea20348},
  url = {https://github.com/SauersML/group-approximation/blob/62b2a02e5b25beb17c555468f68fdd301ea20348/research/artifacts/two-tapes-branches/sign-stability.md}
}

@online{SauersNonabelian,
  author = {{SauersML}}, title = {Nonabelian Differentiation: Matrix Units Work; Cancellation Remains},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {99e0c940ac3d46ec96d9d26d7a15a2791ec39435},
  url = {https://github.com/SauersML/group-approximation/blob/99e0c940ac3d46ec96d9d26d7a15a2791ec39435/research/artifacts/two-tapes-branches/nonabelian-diff.md}
}

@online{SauersHankel,
  author = {{SauersML}}, title = {Twisted {Hankel} Review and a Sharp Finite-Box Variant},
  organization = {{SauersML/group-approximation}}, date = {2026-12-14},
  version = {653792f49afb00d9add2cf6452e2117daf73e834},
  url = {https://github.com/SauersML/group-approximation/blob/653792f49afb00d9add2cf6452e2117daf73e834/research/artifacts/two-tapes-branches/hankel-review.md}
}

@article{DraismaQuasi,
  author = {Draisma, Jan and Eggermont, Rob H. and Seynnaeve, Tim and Tairi, Nafie and Ventura, Emanuele},
  title = {Quasihomomorphisms from the Integers into {Hamming} Metrics},
  journaltitle = {Algebraic Combinatorics}, volume = {7}, number = {3}, date = {2024},
  pages = {843--851}, doi = {10.5802/alco.348}
}

@online{MullerJordan,
  author = {M{\"u}ller, Peter},
  title = {A Note about {Jordan}'s Bound on the Size of Finite Linear Groups},
  date = {2026-03-16}, version = {1},
  eprinttype = {arxiv}, eprint = {2603.15813v1}, eprintclass = {math.GR},
  url = {https://arxiv.org/abs/2603.15813v1}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a printed statement, including definitions and
auxiliary declarations where the statement combines several facts, and the files that contain them.
For \cref{thm:A,thm:B,thm:C,thm:D} they are declarations of batch \texttt{B0163} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0052/lean} of \cite{li2026math}. For the other rows that name a file
\texttt{P0052/\dots}, they are declarations of that Lake project and, where the row also names files
\texttt{B0163/\dots}, of batch \texttt{B0163}. For all other rows they are declarations of batch
\texttt{B0163}. The row of
\cref{thm:A} also contains a declaration of Mathlib, where a path such as
\path{Mathlib/GroupTheory/Schreier.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0052/lean/lake-manifest.json}.

A path such as \texttt{B0163/Abelian/Core.lean} denotes the file
\path{batches/B0163/B0163/Abelian/Core.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0163}, and the names in it are relative to the namespace \texttt{B0163}; the definitions of
\path{B0163/Statements/Main.lean} lie in the namespace \texttt{B0163.Statements} and are written
\path{Statements.AddLinearRankStable} and so on. A path such as \texttt{P0052/Theorems.lean} denotes
the file \path{papers/P0052/lean/P0052/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0052}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{def:stable}] \path{Statements.LinearRankStable}, \path{Statements.AddLinearRankStable}, \path{Statements.NormalisedUniformRankStable}, in \path{B0163/Statements/Main.lean}
\item[\cref{thm:A}] \path{Statements.VirtuallyAbelianIffUniformRankStable}, \path{R0403}, \path{thm_classification}, \path{normalisedUniformRankStable_of_linear}, \path{exists_hom_of_abelian_subgroup_char_zero}, \path{virtually_abelian_iff_uniform_rank_stable}, \path{fg_abelian_exists_hom_rank_sub_le}, \path{natCast_card_torsion_ne_zero}, \path{exists_hom_of_abelian_subgroup}, \path{Subgroup.fg_of_index_ne_zero}, \path{cor_modulus_div}, \path{cor_modulus_zero}, in \path{B0163/Statements/Main.lean}, \path{B0163/Verify.lean}, \path{P0052/Theorems.lean}, \path{B0163/Classification/Main.lean}, \path{B0163/Abelian/Main.lean}, \path{B0163/Abelian/Countable.lean}, \path{B0163/VirtuallyAbelian/Main.lean}, \path{Mathlib/GroupTheory/Schreier.lean}, \path{P0052/Corollaries.lean}
\item[\cref{thm:B}] \path{Statements.AbelianUniformRankStable}, \path{R0401}, \path{thm_abelian}, in \path{B0163/Statements/Main.lean}, \path{B0163/Verify.lean}, \path{P0052/Theorems.lean}
\item[\cref{thm:C}] \path{Statements.VirtuallyAbelianUniformRankStable}, \path{R0402}, \path{thm_transfer}, in \path{B0163/Statements/Main.lean}, \path{B0163/Verify.lean}, \path{P0052/Theorems.lean}
\item[\cref{prop:finite-groups}] \path{cor_finite_group}, \path{finrank_range_pi_le}, \path{finrank_range_le_of_eq_zero}, in \path{P0052/FiniteGroups.lean}, \path{B0163/VirtuallyAbelian/Induced.lean}, \path{B0163/VirtuallyAbelian/Approx.lean}
\item[\cref{lem:global}] \path{IsSubspaceAction.exists_invariant}, \path{almost_invariant_subspace}, in \path{B0163/Subspace/AlmostInvariant.lean}, \path{B0163/Subspace/ProjectiveAction.lean}
\item[\cref{lem:local}] \path{IsSubspaceAction.exists_nested_triple}, in \path{B0163/Subspace/Nested.lean}
\item[\cref{lem:graph}] \path{finrank_graph_le_inf_map}, \path{graph_map_units}, \path{finrank_graph_inf_add_rank}, \path{rank_sub_conj}, \path{finrank_range_commutator_add_le}, \path{rank_commutator_sum_le}, in \path{B0163/Subspace/MatrixAction.lean}, \path{B0163/Rank/Graph.lean}, \path{B0163/Abelian/CommutatorAverage.lean}
\item[\cref{lem:commuting}] \path{exists_commuting_rank_le}, \path{exists_equivariant_rank_le}, \path{IsAveragingSet.exists_invariant_compl}, in \path{B0163/Subspace/MatrixAction.lean}, \path{B0163/Subspace/Equivariant.lean}
\item[\cref{lem:differentiation}] \path{exists_derivative_factorisation}, \path{fractionDerivation_div}, \path{fractionDerivation_mul}, \path{exists_eval_ne_zero}, in \path{B0163/Abelian/Differentiation.lean}, \path{B0163/RationalFunction/Derivation.lean}, \path{B0163/RationalFunction/Specialization.lean}
\item[\cref{lem:filtered}] \path{exists_sum_rank_blockHankel_le}, \path{blockHankel}, \path{diagonalBlock}, \path{diagonalBlock_mul}, \path{blockFiltration}, \path{gradedPiece}, \path{finrank_inf_blockFiltration_succ}, \path{sum_finrank_gradedPiece}, \path{exists_kernel_blockTriangular}, \path{exists_cokernel_blockTriangular}, \path{rank_blockDiagonalPart_le}, \path{sum_rank_diagonalBlock_le}, \path{sum_rank_mul_le}, in \path{B0163/Abelian/CharacterFiltration.lean}, \path{B0163/Powers/Eigenprojection.lean}
\item[\cref{prop:selection}] \path{exists_near_family}, \path{card_carrySet_mul_le}, \path{box}, \path{card_box}, \path{card_box_add_le}, \path{one_sub_mul_add_pow_le}, \path{card_image_add_sdiff_box_le}, \path{reduction}, \path{symmetricLift}, \path{reduction_injOn}, \path{card_filter_valMinAbs_add_ne_le}, \path{card_carrySet_le}, \path{reducedBox}, \path{card_image_reducedBox_sdiff_le}, \path{conjugateTranslation}, \path{conjugateTranslation_val}, \path{carrySet}, \path{rank_conjugateTranslation_sub_le}, \path{rank_commutator_conjugateTranslation_le}, \path{blockTranslation}, \path{blockTranslation_mul}, \path{translation}, \path{rank_blockTranslation_le}, \path{rank_commutator_sum_le}, \path{exists_derivative_factorisation}, \path{card_characters}, \path{characterEmbedding}, \path{characterProjection}, \path{characterProjection_mul_characterEmbedding}, \path{sum_characterEmbedding_mul_characterProjection}, \path{blockTranslation_mul_characterEmbedding}, \path{mul_characterEmbedding}, \path{sum_rank_characterProjection_mul_le}, \path{characterBasis}, \path{characterBasisInv}, \path{blockTriangular_characterBasisInv_mul_mul}, \path{diagonalBlock_characterBasisInv_mul_mul}, \path{rank_smul_le}, \path{rank_mul_mul_sub_le}, \path{rank_blockHankel_smul}, \path{rank_le_rank_blockHankel}, \path{exists_good_character}, in \path{B0163/Abelian/Family.lean}, \path{B0163/Abelian/Box.lean}, \path{B0163/Abelian/Reduction.lean}, \path{B0163/Abelian/Operators.lean}, \path{B0163/Abelian/BlockTranslation.lean}, \path{B0163/Abelian/CommutatorAverage.lean}, \path{B0163/Abelian/Differentiation.lean}, \path{B0163/Abelian/Characters.lean}, \path{B0163/Abelian/CharacterBasis.lean}, \path{B0163/Abelian/Pigeonhole.lean}
\item[\cref{lem:flat}] \path{exists_hom_of_rank_blockHankel_succ}, \path{eq_of_mul_rightBlock_eq}, \path{eq_of_leftBlock_mul_eq}, \path{exists_hom_of_rank_blockHankel}, \path{exists_shift}, \path{eq_of_mul_eq}, \path{blockHankel_eq_mul}, \path{rank_blockHankel_mono}, \path{rank_eq_of_rank_mul_eq}, \path{exists_mul_eq_one_of_rank_eq}, \path{exists_mul_eq_one_of_rank_eq'}, \path{pow_mul_eq_of_step}, \path{add_single_mem_box}, \path{commutingPower_single}, \path{single_mem_box_one}, \path{commutingPower}, \path{commutingPower_add}, \path{exists_rank_factor}, in \path{P0052/Hankel.lean}, \path{B0163/Abelian/Hankel.lean}, \path{B0163/Abelian/Box.lean}, \path{B0163/Abelian/Compactness.lean}, \path{B0163/Rank/Extension.lean}
\item[\cref{lem:dimension}] \path{exists_hom_rank_sub_le}, \path{exists_invariant_submodule_of_closure}, \path{exists_hom_pad}, \path{exists_reindex_hom}, \path{exists_hom_restrict}, \path{rank_one_sub_mul_le}, \path{exists_invariant_submodule_finrank}, \path{exists_common_eigenvector}, \path{finrank_comap_mkQ}, in \path{B0163/Abelian/InvariantRestriction.lean}, \path{B0163/Subspace/CommutingFamily.lean}
\item[\cref{prop:finite-tests}] \path{exists_hom_near_on_finset}, \path{eq_zero_of_rank_eq_zero}, \path{exists_step_le}, \path{exists_box_superset}, \path{rank_sub_le_of_near_hom}, \path{card_mul_le_of_average}, \path{rank_blockHankel_mono}, \path{exists_near_family}, \path{exists_cast_ne_zero}, \path{box_sub_subset_filter}, \path{closure_box_one}, \path{card_box}, \path{card_box_pos}, \path{card_box_le_two_mul}, \path{one_sub_mul_add_pow_le}, \path{exists_hom_conj}, \path{exists_units_rank_sub_le}, \path{rank_mul_sub_mul_le}, in \path{B0163/Abelian/Core.lean}, \path{B0163/Abelian/Hankel.lean}, \path{B0163/Abelian/Family.lean}, \path{B0163/Abelian/Reduction.lean}, \path{B0163/Abelian/Box.lean}, \path{B0163/Abelian/InvariantRestriction.lean}, \path{B0163/Rank/Basic.lean}
\item[\cref{prop:descent}] \path{exists_hom_trivial_on}, \path{rank_le_of_mulVec_mem}, \path{unitLinearEquiv}, \path{almost_invariant_subspace}, in \path{B0163/Abelian/Quotient.lean}, \path{B0163/Subspace/ProjectiveAction.lean}
\item[\cref{thm:countable}] \path{countable_abelian_exists_hom_of_finset}, \path{exists_common_zero_of_countable}, \path{eval_homRelation_mul}, \path{eval_homRelation_one}, \path{eval_homRelation_rank}, in \path{B0163/Abelian/Countable.lean}
\item[\cref{lem:conversion}] \path{cor_conversion_general}, \path{cor_conversion_int_general}, \path{cor_conversion_sharp}, \path{cor_conversion_int_sharp}, \path{finrank_range_le_comp_add}, \path{rank_zpow_sub_one_mul_le}, \path{exists_invariant_of_commute}, \path{codim_comap_le}, \path{codim_inf_le}, \path{exists_linearEquiv_eq_on}, \path{finrank_range_le_of_eq_zero}, \path{exists_invariant_submodule_finrank}, in \path{P0052/Conversion.lean}, \path{B0163/VirtuallyAbelian/Approx.lean}, \path{B0163/Subspace/CommutingFamily.lean}
\item[\cref{lem:injective}] \path{exists_hom_of_intertwiner}, \path{exists_linearEquiv_eq_on}, \path{map_eq_of_invariant}, \path{finrank_range_le_of_eq_zero}, \path{finrank_range_add_le}, \path{finrank_range_sub_le}, \path{finrank_range_comp_of_injective}, \path{almost_invariant_subspace}, in \path{B0163/VirtuallyAbelian/Approx.lean}, \path{B0163/Subspace/ProjectiveAction.lean}
\item[\cref{thm:induction}] \path{exists_hom_of_abelian_subgroup}, \path{linearRankStable_of_abelian_subgroup}, \path{linearRankStable_of_addLinearRankStable}, \path{virtually_abelian_uniform_rank_stable}, \path{cosetCocycle_mul}, \path{cosetCocycle_one}, \path{inducedRepresentation}, \path{rank_block_le}, \path{cosetIntertwiner_injective}, \path{finrank_range_pi_le}, \path{finrank_range_induced_sub_le}, \path{exists_common_eigenvector_of_commute}, \path{exists_invariant_extension}, \path{exists_common_eigenvector}, \path{fg_abelian_exists_hom_rank_sub_le}, \path{fg_abelian_exists_hom_rank_sub_le_all_char}, \path{countable_abelian_exists_hom_of_finset}, \path{natCast_card_torsion_ne_zero}, in \path{B0163/VirtuallyAbelian/Main.lean}, \path{B0163/VirtuallyAbelian/Induced.lean}, \path{B0163/Subspace/CommutingFamily.lean}, \path{B0163/Abelian/Main.lean}, \path{B0163/Abelian/Quotient.lean}, \path{B0163/Abelian/Countable.lean}
\item[\cref{prop:separation}] \path{irreducible_gives_far_compression}, \path{exists_compression_one}, \path{le_of_near_representation_one}, \path{IsIrreducibleRep}, \path{codim_inf_le}, \path{inclusionMatrix}, \path{projectionMatrix}, \path{rank_one_sub_inclusionMatrix_mul_le}, \path{inclusionMatrix_mulVec_injective}, \path{exists_linearEquiv_eq_on}, \path{finrank_range_le_of_eq_zero}, \path{IsSubspaceAction.exists_invariant}, \path{isSubspaceAction_of_proportional}, in \path{P0052/Compression.lean}, \path{P0052/Degrees.lean}, \path{P0052/Conversion.lean}, \path{B0163/NearRepresentation/Irreducible.lean}, \path{B0163/VirtuallyAbelian/Approx.lean}, \path{B0163/Subspace/AlmostInvariant.lean}, \path{B0163/Subspace/ProjectiveAction.lean}
\item[\cref{cor:degrees}] \path{cor_degree_normalised}, \path{cor_degree_linear}, \path{cor_unbounded}, \path{IsIrreducibleRep}, \path{irreducible_gives_far_near_representation}, in \path{P0052/Degrees.lean}, \path{B0163/NearRepresentation/Irreducible.lean}
\item[\cref{cor:Z-negative}] \path{cor_int_of_irreducible}, \path{cor_int_rat}, \path{cor_int_finite}, \path{cor_int_of_unbounded}, \path{exists_irreducibleRep_of_irreducible}, \path{exists_irreducibleRep_finite}, \path{isIrreducibleRep_mulRep}, \path{mulRep}, \path{exists_irreducible_of_infinite_closure}, \path{cor_int_of_infinite_closure}, \path{linearRankStable_of_add_int}, \path{cor_unbounded}, in \path{P0052/Negative.lean}, \path{P0052/Basic.lean}, \path{P0052/Degrees.lean}
\item[\cref{lem:index}] \path{jordan_half}, \path{norm_conj_mul_inv_sub_one_le}, \path{commutator_eq_one_of_half}, \path{commute_of_norm_lt_half}, \path{jordan_finite_linear_groups}, \path{commute_of_norm_lt}, \path{commutator_eq_one}, \path{eq_one_of_norm_pow_sub_one_lt}, \path{norm_commutator_sub_one_le}, \path{norm_groupOperator}, \path{norm_groupCLM_le}, \path{finrank_continuousLinearMap}, \path{card_le_of_separated_of_norm_le_complex}, \path{card_le_of_separated_of_norm_le}, \path{exists_subgroup_commute_of_finite_range}, \path{exists_injective_ringHom_complex}, in \path{P0052/Jordan.lean}, \path{B0163/Jordan/Main.lean}, \path{B0163/Jordan/InvariantNorm.lean}, \path{B0163/Jordan/Packing.lean}, \path{B0163/Jordan/CharZero.lean}
\item[\cref{prop:necessity}] \path{virtually_abelian_of_normalisedUniformRankStable}, \path{finite_setOf_index_le}, \path{finite_setOf_index_eq}, \path{eq_of_trivial_on_irreducible}, \path{exists_matrix_representation_of_irreducible}, \path{mem_of_regular_trivial}, \path{finite_range_regular}, \path{IsAveragingSet.exists_invariant_compl}, \path{irreducible_gives_far_near_representation}, \path{cor_degree_normalised}, in \path{B0163/Classification/Main.lean}, \path{B0163/Classification/FiniteIndex.lean}, \path{B0163/Classification/Irreducible.lean}, \path{B0163/Subspace/Equivariant.lean}, \path{B0163/NearRepresentation/Irreducible.lean}, \path{P0052/Degrees.lean}
\item[\cref{thm:D}] \path{Statements.PowersOfAlmostCommuting}, \path{R0404}, \path{thm_powers}, \path{powers_of_almost_commuting}, \path{rank_sub_one_le_of_near_multiplicative}, \path{rank_pow_sub_pow_le_of_almost_commuting}, \path{int_near_homomorphism_bounded}, \path{rank_sub_one_le_of_mul}, \path{rank_sub_one_le_iterate}, \path{mul_sub_mul_eq_conj_commutator}, in \path{B0163/Statements/Main.lean}, \path{B0163/Verify.lean}, \path{P0052/Theorems.lean}, \path{B0163/Powers/Main.lean}
\item[\cref{lem:powers}] \path{rank_pow_sub_pow_le_of_commuting}, \path{partialDerivative}, \path{partialDerivative_mul}, \path{partialDerivative_matrix_mul}, \path{partialDerivative_matrix_sub}, \path{partialDerivative_matrix_sum}, \path{partialDerivative_matrix_genericEmbedding}, \path{partialDerivative_smul_genericEmbedding}, \path{rank_add_add_sub_le}, \path{fractionDerivation_mul}, \path{rank_sum_pow_mul_le}, \path{rank_sum_smul_le_generic}, \path{sum_eigenprojection}, \path{pow_mul_eigenprojection}, \path{eigenprojection_mul_eigenprojection_fin}, \path{commute_eigenprojection}, \path{rank_le_sum_rank_mul}, \path{sum_rank_mul_le}, in \path{B0163/Powers/Derivative.lean}, \path{B0163/RationalFunction/Derivation.lean}, \path{B0163/Powers/Generic.lean}, \path{B0163/Powers/Eigenprojection.lean}
\item[\cref{prop:good-period}] \path{cor_prefix_closure}, \path{rank_sub_one_le_of_primitiveRoot}, \path{rank_sub_one_le_of_algebraicClosure}, \path{units_map_val}, \path{units_map_pow_val}, \path{rank_map_eq}, \path{powerExtension_add_self}, \path{powerExtension_of_le}, \path{powerExtension_step}, \path{perturbedShift_pow_val}, \path{cyclicShift_pow_val}, \path{cyclicShift_pow_self}, \path{rank_powerExtension_sub_le}, \path{rank_shiftCoefficient_sub_le}, \path{rank_perturbedShift_pow_sub_le}, \path{rank_perturbedShift_sub_cyclicShift_le}, \path{rank_commutator_cyclicShift_perturbedShift_le}, \path{mul_rank_le_rank_blockShift_const}, \path{blockShift_mul}, \path{blockShift_mul_inv}, \path{rank_blockShift_le}, \path{mul_rank_le_rank_blockShift}, in \path{P0052/Powers.lean}, \path{B0163/Powers/Main.lean}, \path{B0163/Rank/Extension.lean}, \path{B0163/Powers/Operators.lean}, \path{B0163/Powers/Shift.lean}
\end{itemize}
\end{small}

\end{document}